\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{url}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}
\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Reg}{\mathcal{R}}          
\newcommand{\Hcl}{\mathcal{H}}          
\newcommand{\aaa}{\mathbf{a}}           
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\cG}{G^{\mathsf c}}         
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\Col}{Col}
\DeclareMathOperator{\HD}{HD}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\inj}{inj}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Lm}{\mathsf{L}}            
\newcommand{\Sp}{\mathsf{S}}            
\newcommand{\Dev}{\mathcal{D}}          

\newcommand{\OF}[1]{\cite[#1]{OF}}
\newcommand{\BD}[1]{\cite[#1]{BD}}
\newcommand{\DHo}[1]{\cite[#1]{DH}}
\newcommand{\HDa}[1]{\cite[#1]{HDa}}

\newcommand{\leanname}[1]{\texttt{\detokenize{#1}}}
\newcommand{\leanversion}{4.36.0}
\newcommand{\leanrepository}{\url{https://github.com/emmavine/asymptotic-combinatorics}}
\newcommand{\leanfolder}{\leanname{random-unions/lean}}
\newcommand{\leanstatements}{\leanname{Challenge.lean}}
\newcommand{\leannamespaceodd}{\leanname{OddFactors}}
\newcommand{\leansize}{The whole development has 639 files and 241\,518 lines; 53 of these files, with 10\,740 lines, were written for odd $N$.}
\newcommand{\leanavailability}{The code is in the folder \leanfolder{} of the repository \leanrepository. It contains the developments for even and for odd $N$, and copies of the parts of the earlier developments that are used, so that it can be checked on its own. One of these parts, a lower bound for permanents, is derived from a formalization by Nima Anari; see the file \leanname{NOTICE}. \leansize}
\newcommand{\leanaudit}{For even $N$, and for the theorems in which $N$ is arbitrary in the code, the formal statements have been compared with the text by a second AI agent, which found no discrepancy; it read the statements and did not compile the code. The five statements for odd $N$ have been compared with the present text by an AI agent that wrote neither the code nor the text; it read the statements and did not compile the code. (At that time they came with their own copies of the definitions, which are now shared with the statements for even $N$.) The development for even $N$, including the parts taken from the earlier articles, has been recompiled from scratch, file by file, and so have the files written for odd $N$, before the two were put into one project. In the joint project, the files written for odd $N$ and all the files that depend on the common file of statements have been compiled again; the other files for even $N$ are unchanged. The joint project has not been rebuilt from scratch in a single run. A script has checked that the statements of \leanstatements{} are those that are proved. The script \leanname{check.sh} in the same folder builds everything, repeats this check and lists the axioms that are used.}

\pdftrailerid{}
\hypersetup{pdftitle={Unions of disjoint random regular graphs},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}
\raggedbottom

\title{Unions of disjoint random regular graphs}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\subjclass[2020]{Primary 05C80; Secondary 05C70, 05A16}
\keywords{Random regular graph, regular factor, perfect matching, one-factorization, 2-factor, sprinkling, total variation distance, asymptotic enumeration}

\begin{abstract}
Choose two edge-disjoint regular graphs of degrees $d_1$ and $d_2$ on $N$ vertices, uniformly among all such pairs. We prove that, as $d_1+d_2\to\infty$, the law of their union is within $o(1)$, in total variation, of the uniform law on $(d_1+d_2)$-regular graphs, and that the two graphs and their union can be coupled simultaneously with uniform ones if also $N-d_1,N-d_2\to\infty$. This proves two conjectures of Isaev, McKay, Southwell and Zhukovskii. We prove the same for the union of $d$ disjoint perfect matchings, as $d\to\infty$, for all even $N>d$. Portier proved this for $d\le N^{1/10}$ and conjectured it for $d=o(N)$; with classical results for bounded $d$ it implies a contiguity conjecture of Hollom, Lichev, Mond, Portier and Wang. The proofs are by counting: in a uniform $s$-regular graph, the numbers of one-factorizations and of $d$-factors, divided by explicit functions, tend to $1$ in $L^1$ as $s\to\infty$. We also obtain, for a fixed number of factors, the formula conjectured by Hasheminezhad and McKay for the number of partitions of $K_N$ into regular factors of given degrees, which was known conditionally on a preprint of Isaev and McKay. The proofs rest on enumeration theorems of earlier preprints. The main theorems have been verified in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Unions of random regular graphs}
Let $\mu_d$ be the uniform law on the set $\Reg_d$ of the $d$-regular graphs with vertex set $[N]=\{1,\dots,N\}$. Two graphs on $[N]$ are \emph{disjoint} if they have no common edge. Choose several regular graphs of given degrees, uniformly among all tuples of \emph{pairwise disjoint} graphs with these degrees, and take their union. Equivalently, choose the graphs independently and uniformly, and condition on the event that they are pairwise disjoint. Is the union close to a uniform random regular graph?

We answer this question in two cases: many perfect matchings, for even $N$, and two regular graphs of any degrees, for all $N$. A $d$-regular graph on $[N]$ exists if and only if $0\le d\le N-1$ and $Nd$ is even. So for odd $N$ all the degrees are even, and there is no perfect matching. We write $\TV$ for the total variation distance.

\begin{maintheorem}\label{thm:union}
For every $\eps>0$ there is $D_0$ such that, for every $d\ge D_0$ and every even $N>d$, pairwise disjoint $d$-tuples of perfect matchings of $K_N$ exist, and the law $\nu_d$ of the union of a uniform one satisfies
\[
 \TV(\nu_d,\mu_d)\le\eps .
\]
\end{maintheorem}

\begin{maintheorem}\label{thm:pair}
For every $\eps>0$ there is $K$ such that the following holds for every $N$ and all integers $d_1,d_2\ge1$ such that $Nd_1$ and $Nd_2$ are even and $K\le d_1+d_2\le N-1$. There are pairs of disjoint graphs on $[N]$, the first $d_1$-regular and the second $d_2$-regular. Let $(G_1,G_2)$ be uniform among them.
\begin{enumerate}
\item[(i)] The law of $G_1\cup G_2$ is at total variation distance at most $\eps$ from $\mu_{d_1+d_2}$.
\item[(ii)] If moreover $N-d_1\ge K$ and $N-d_2\ge K$, then there are random graphs $G_1,G_2,H_1,H_2,H$ on one probability space such that $(G_1,G_2)$ has the law above, $H_1,H_2,H$ have the laws $\mu_{d_1},\mu_{d_2},\mu_{d_1+d_2}$, and
\[
 \PP\bigl(H_1=G_1,\ H_2=G_2,\ H=G_1\cup G_2\bigr)\ge1-\eps .
\]
\end{enumerate}
\end{maintheorem}

In both theorems the distance tends to $0$ as the degree of the union tends to infinity, whatever $N$ (where $N$ has to be even in Theorem~\ref{thm:union}). So every property that has probability tending to $1$ for one of the two random graphs has it for the other. Nothing is said about the speed of convergence, nor about the joint law of $H_1,H_2,H$.

\subsection{Counting}\label{ss:counting}
Theorem~\ref{thm:union} and Theorem~\ref{thm:pair}(i) are equivalent to concentration properties of numbers of factorizations, by Lemma~\ref{lem:law} below. Let $\E_d$ be the expectation under $\mu_d$. The law $\nu_d$ gives to a graph $G$ a probability proportional to the number $\Col(G)$ of ways to write $G$ as the union of $d$ numbered disjoint perfect matchings, that is, to the number of \emph{ordered one-factorizations} of $G$. In the same way, the probability that $G_1\cup G_2=G$ is proportional to the number $Z_{d_1}(G)$ of $d_1$-factors of $G$, where an \emph{$a$-factor} is a spanning $a$-regular subgraph, connected or not. Put
\begin{equation}\label{eq:B}
 c=\sqrt2\,\e^{1/4},\qquad W(s)=\Bigl(\frac{s!}{s^{s/2}}\Bigr)^{N},\qquad B(s,d)=c\,\frac{W(s)}{W(d)\,W(s-d)}\quad(1\le d<s),
\end{equation}
\begin{equation}\label{eq:Md}
 M_d=c^{\,d-1}\,W(d)\,\e^{-d/(6N)} .
\end{equation}

\begin{maintheorem}\label{thm:count}
\begin{enumerate}
\item[(i)] As $N\to\infty$ through the even integers, $\E_d\Col=(1+o(1))\,M_d$, uniformly for $1\le d\le N-1$.
\item[(ii)] For every $\eps>0$ there is $D_0$ such that, for every $d\ge D_0$ and every even $N>d$, one has $\E_d\Col>0$ and
\[
 \E_d\Bigl|\frac{\Col}{\E_d\Col}-1\Bigr|\le\eps,\qquad \E_d\Bigl|\frac{\Col}{M_d}-1\Bigr|\le\eps .
\]
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}\label{thm:number}
For every $\eps>0$ there is $K$ such that, for every $N$ and all integers $s,d$ such that $Ns$ and $Nd$ are even, $K\le s\le N-1$ and $1\le d<s$,
\[
 \E_s\Bigl|\frac{Z_d}{B(s,d)}-1\Bigr|\le\eps .
\]
\end{maintheorem}

For fixed $s$ and $d$, the second moment and the limit law of $Z_d/\E_sZ_d$ are studied by Adler and Haber \cite{AH} (we have consulted only the abstract of this preprint).

Table~\ref{tab:ten} illustrates Theorems~\ref{thm:union} and~\ref{thm:count} for $N=10$. It was obtained by an exact computer enumeration, and it says nothing about the asymptotic behaviour. For $d\in\{8,9\}$ the distance is $0$, since all graphs of this degree are isomorphic.

\begin{table}[ht]
\centering
\begin{tabular}{c r r c c}
\toprule
$d$ & number of $d$-regular graphs & $\E_d\Col$ & $\E_d\Col/M_d$ & $\TV(\nu_d,\mu_d)$\\
\midrule
3 & 11180820 & 13.46 & 1.018 & 0.211\\
4 & 66462606 & 327.30 & 1.013 & 0.096\\
5 & 66462606 & 20895.01 & 1.005 & 0.046\\
6 & 11180820 & 3010330.36 & 0.995 & 0.019\\
7 & 286884 & 876456518.61 & 0.984 & 0.007\\
\bottomrule
\end{tabular}
\medskip
\caption{The case $N=10$ (exact enumeration, rounded).}\label{tab:ten}
\end{table}

The same method gives the number of partitions of the complete graph into a fixed number of regular factors. For positive integers $d_1,\dots,d_r$ with sum $N-1$ and every $Nd_i$ even, let $R(d_1,\dots,d_r)$ be the number of ordered partitions of the edges of $K_N$ into spanning subgraphs $G_1,\dots,G_r$, with $G_i$ $d_i$-regular, and let
\begin{equation}\label{eq:Phi}
 \Phi(d_1,\dots,d_r)=c^{\,r-1}\,\frac{W(N-1)}{\prod_{i=1}^rW(d_i)} .
\end{equation}

\begin{maintheorem}\label{thm:fixed}
Fix $r\ge1$. As $N\to\infty$,
\[
 R(d_1,\dots,d_r)=(1+o(1))\,\Phi(d_1,\dots,d_r),
\]
uniformly over all integers $d_1,\dots,d_r\ge1$ with $d_1+\dots+d_r=N-1$ and every $Nd_i$ even.
\end{maintheorem}

Three more theorems are stated in Section~\ref{sec:statements}: on disjoint factors of bounded degrees, whose number may grow (Theorem~\ref{thm:factors}), on the factors of a dense pseudorandom graph (Theorem~\ref{thm:host}), which is the main tool for Theorem~\ref{thm:number}, and on Hamiltonian decompositions (Theorem~\ref{thm:hamilton}).

\subsection{What was known, and the conjectures}\label{ss:known}

\emph{Matchings.} For every fixed $d\ge3$ the laws $\nu_d$ and $\mu_d$ are contiguous as $N\to\infty$: a sequence of events has probability tending to $0$ under one of them if and only if it does under the other. This is classical; see Janson \cite{Janson}, Molloy, Robalewska, Robinson and Wormald \cite{MRRW} and the survey of Wormald \cite{Wor} (we have not consulted these three works; see Section~\ref{sec:consequences}). When $d\to\infty$ one may hope for the stronger statement of Theorem~\ref{thm:union}. Portier \cite[Theorem~1.2]{Por} proved it for $d\to\infty$ with $d\le N^{1/10}$, and conjectured, among the directions for future work, that it extends to $d=o(N)$. Theorem~\ref{thm:union} confirms this conjecture, and there is no upper restriction on $d$. For $d\le N^{1/10}$ the result is Portier's, and the proof given here does not use it; as far as we know, it is new for larger $d$.

Hollom, Lichev, Mond, Portier and Wang \cite{HLMPW} had proved, for $3\le d\le N^{1/10}$, that an event which has probability $1-o(1)$ under $\nu_d$ also has probability $1-o(1)$ under $\mu_d$ \cite[Theorem~1.5]{HLMPW}. They conjectured that for $3\le d\le N-3$ the two laws have the same events of probability $1-o(1)$ \cite[Conjecture~1.6]{HLMPW}. For $d\to\infty$ this is a consequence of Theorem~\ref{thm:union}, and for bounded $d$ it is the classical contiguity. The two cases together give the whole conjecture (Corollary~\ref{cor:contiguity}).

\emph{Two regular graphs.} Isaev, McKay, Southwell and Zhukovskii \cite{IMSZ} stated two conjectures on a uniform pair $(G_1,G_2)$ of disjoint regular graphs of degrees $d_1,d_2$ with $d_1+d_2\le N-1$. If $d_1+d_2\to\infty$, then $G_1\cup G_2$ can be coupled with a uniform $(d_1+d_2)$-regular graph so that the two are equal with probability $1-o(1)$ \cite[Conjecture~1.2]{IMSZ}. If $\min\{d_1+d_2,N-d_1,N-d_2\}\to\infty$, then $(G_1,G_2)$ can be coupled with three uniform regular graphs of degrees $d_1$, $d_2$ and $d_1+d_2$ which are equal to $G_1$, $G_2$ and $G_1\cup G_2$ with probability $1-o(1)$ \cite[Conjecture~1.1]{IMSZ}. They proved both in several sparse and dense ranges \cite[Theorem~1.3]{IMSZ}, and Portier proved the first one for $N$ even and $d_1+d_2\le N^{1/10}$ \cite[Theorem~1.3]{Por}.

\emph{Theorem~\ref{thm:pair} proves these two conjectures.} (The theorem assumes $d_1,d_2\ge1$. If $d_1$ or $d_2$ is $0$, the conjectures are trivial: one of the two graphs has no edge, and the other one is uniform.) The same authors also conjectured that the mean number of $d$-factors of a uniform $s$-regular graph is
\[
 (1+o(1))\,c\,\bigl(\lambda^\lambda(1-\lambda)^{1-\lambda}\bigr)^{Ns/2}\binom sd^{N},\qquad\lambda=\frac ds,
\]
for all $1\le d<s\le N-1$ \cite[Conjecture~1.6]{IMSZ}. This expression is equal to $(1+o(1))B(s,d)$, and the conjecture is contained in the case $r=3$ of Theorem~\ref{thm:fixed}; see Proposition~\ref{prop:mean}. They proved it when $d$ and $s-d$ are large compared with $N/\log N$ \cite[Theorem~1.7]{IMSZ}; for bounded $d$ it is \BD{Corollary~D}.

For odd $N$ and even degrees, parts of these results were known: the ranges of \cite[Theorems~1.3 and~1.7]{IMSZ} and, \emph{conditionally} on a theorem of a preprint of Isaev and McKay \cite[Theorem~1.2]{IM}, further dense ranges. Namely, the formula of Theorem~\ref{thm:host} below for $N^\sigma\le d\le g-N^\sigma$, for a fixed $\sigma>0$, is derived from that theorem in \cite[Theorem~2]{RF}; with the arguments of Sections~\ref{sec:large} and~\ref{sec:pairs} it gives \cite[Conjecture~1.2]{IMSZ} when $d_1+d_2\ge c_0N$ and $d_1,d_2\ge N^\sigma$. When one of the two degrees is bounded, \cite[Conjecture~1.2]{IMSZ} follows from \cite{BD} alone (Remark~\ref{rem:two}). As far as we know, the other cases of the two conjectures on unions are new for odd $N$.

\emph{A fixed number of factors.} Hasheminezhad and McKay \cite[Conjecture~1.2]{HM} conjectured that $R\sim\Phi$ whenever the number $r$ of factors is $o(N)$; their formula is written in another form, and \eqref{eq:Phi} is equal to it. Theorem~\ref{thm:fixed} proves the formula for \emph{fixed} $r$, without any other condition on the degrees. It does not treat numbers of factors that grow with $N$, which the conjecture allows. For $r=2$ the formula is the enumeration of regular graphs by McKay and Wormald \cite{MWdense,MW} and by Liebenau and Wormald \cite{LW}. For $r\ge3$ it was known when all the factors but one have small total degree, and in some other ranges \cite[Section~3]{HM}; for $r=3$ when two of the degrees are large compared with $N/\log N$ \cite[Theorem~1.7]{IMSZ}; and, with any number of factors, for the lists of degrees treated in \cite{BD,FL}, for instance when every degree is either bounded or at least a constant multiple of $N$. In \cite{RF} we derived the whole statement of Theorem~\ref{thm:fixed}, for even and odd $N$, from the theorem of Isaev and McKay \cite[Theorem~1.2]{IM}, which is so far available as a preprint and whose proof we have not checked. What the present article adds is that this condition is removed: the proof does not use \cite{IM}.

\emph{Our earlier articles.} In \DHo{Theorem~C} we proved that, for $b\le d\le N-1-b$ with $b=\lfloor N^{1/200}\rfloor$, the ratio of $\Col(G)$ to a certain product of mean values tends to $1$ \emph{in probability}. That article did not control the mean of $\Col$, and for this reason it did not prove any of the conjectures above. What is new here, for matchings, is the use of the mean, which can be read off the enumeration of \cite{BD}; the passage to $L^1$, hence to total variation; the degrees $d>N-1-b$; and the extension to factors of other degrees. A different statement about the same kind of union is \OF{Corollary~C}: the union of the matchings with $d$ fixed numbers, in a uniform ordered one-factorization of the \emph{whole} graph $K_N$, is close to $\mu_d$ when $d\to\infty$ and $N-1-d\to\infty$. In Theorem~\ref{thm:union} the $d$ matchings are not required to extend to a one-factorization of $K_N$. Corollary~\ref{cor:models} compares the two models, and also the one in which the matchings are chosen one after the other.

\subsection{The ideas}\label{ss:idea}
\emph{Theorems~\ref{thm:union} and~\ref{thm:count}: the mean and a lower bound suffice.} Let $f=\Col/M_d$ on $\Reg_d$. We want to prove that $\E_d|f-1|\to0$. A computation of $\E_df^2$ would require a count of the pairs of one-factorizations of the same graph. This is possible for small $d$ (we use such a computation for $d\le N^{1/100}$), but we do not know how to do it for larger $d$, and we avoid it. Since $f\ge0$,
\begin{equation}\label{eq:trick}
 \E_d|f-1|=\E_df-1+2\,\E_d(1-f)^+ ,\qquad x^+=\max(x,0).
\end{equation}
So it suffices to prove that the \emph{mean} of $f$ is $1+o(1)$, and that $f\ge1-o(1)$ outside an event of small probability. Large values of $f$ need not be excluded separately: the mean leaves no room for them.

A $d$-tuple of disjoint perfect matchings, together with the complement of its union, is a partition of $K_N$ into $d$ factors of degree $1$ and one factor of degree $N-1-d$. The number of such partitions was determined in \cite{BD}, for every $d$, up to a factor $1+o(1)$, and this gives the mean. For the lower bound we use the recursion $\Col(G)=\sum_F\Col(G\setminus F)$, where $F$ runs over the perfect matchings of $G$. If $G$ is a uniform $j$-regular graph and $F$ a uniform perfect matching of $G$, then $G\setminus F$ is almost uniform among the $(j-1)$-regular graphs, with an error controlled by the fluctuations of the number of perfect matchings of random regular graphs of degrees $j$ and $N-j$. So if most $(j-1)$-regular graphs have at least nearly the expected number of one-factorizations, the same holds for most $j$-regular graphs, with a small loss. By an estimate of \cite{BD} the loss is $O(j^{-1-\omega}+(N-j)^{-1-\omega})$ for a constant $\omega>0$, and the sum of these losses over $b\le j\le N-1-b$ is $o(1)$. At the starting degree $b$ a second moment is available. For $d\ge N-1-b$ the complement of $G$ has very small degree, and the formula of \cite{DH} for the number of one-factorizations of dense graphs shows that \emph{all} these graphs have the same number of one-factorizations up to a factor $1+o(1)$.

\emph{Theorem~\ref{thm:host}: the host disappears.} Let $G$ be a dense pseudorandom $g$-regular graph. Removing a perfect matching from an $l$-factor of $G$, and then taking complements in $G$, relates the numbers of $l$-factors and of $(l-1)$-factors of $G$ to the mean numbers of perfect matchings of its $l$-factors and of its $(g-l+1)$-factors. By \cite{DH} each of these means is the corresponding mean for the complete graph, multiplied by a number that depends on $G$ but \emph{not on the degree} of the factor. It cancels in the quotient. So $Z_d(G)$ is asymptotically the same for all these graphs $G$.

\emph{Theorem~\ref{thm:host} for odd $N$: remove $2$-factors.} The same scheme works with $2$-factors in place of perfect matchings, if one can again compare the mean number of $2$-factors of the $l$-factors of $G$ with its value for the complete graph. This comparison is not in \cite{DH}. We use a formula of \cite{BD} for the number of $2$-factors of a \emph{single} pseudorandom $j$-regular graph $H$: up to a factor $1+O(N^{-4})$, it is a function of $j$ and of the normalised numbers of copies in $H$ of finitely many graphs containing a cycle. In a random $j$-factor of $G$ these numbers are very close to explicit values, which are affine functions of $1/j$ and differ from those of the complete graph by $O(N^{-\delta})$. It follows that $G$ changes the logarithm of the number of $2$-factors by $\log\lambda(G)+O(N^{-\delta}/j)$, where $\lambda(G)$ does not depend on $j$. The errors have a small sum over $j$, and $\lambda(G)$ cancels as before.

\emph{Theorem~\ref{thm:number}, large $s$: atypical graphs are very rare.} If $s$ is at least a constant multiple of $N$, all but a proportion $\e^{-N^{3/2}/2}$ of the $s$-regular graphs are pseudorandom. This is so small that for the other graphs the trivial bound $Z_d\le\e^{4N\log N}B(s,d)$ is enough.

\emph{Theorem~\ref{thm:number}, small $s$: factorize the two parts.} Let $s<N/4$ and $e=s-d$, and let $(G_1,G_2)$ be a uniform pair of disjoint graphs of degrees $d,e$. The number of pairs, and the laws of $G_1$ and of $G_2$, are given by numbers of factors of \emph{complements}, which have large degree; so they are known from the previous case, and $G_1$ and $G_2$ are almost uniform. Suppose that $d,e$ are large, and put $X=\Col(G_1)\Col(G_2)/(M_dM_e)$. By Theorem~\ref{thm:count}, $X\ge1-o(1)$ with high probability, and the mean of $X$ is $1+o(1)$, because it counts $s$-tuples of disjoint matchings. By \eqref{eq:trick}, $X$ is close to $1$ in $L^1$. Now sum $X$ over the ways to write a given graph $G$ as $G_1\cup G_2$: the result is $\Col(G)/(M_dM_e)$, which is known for most $G$, and it is close to the number of terms, which is $Z_d(G)$. If $d$ is bounded, only $G_2$ is factorized, and Theorem~\ref{thm:factors} is used instead. For odd $N$, perfect matchings are replaced by $2$-factors, and Theorem~\ref{thm:count} by Theorem~\ref{thm:factors}.

\emph{Theorem~\ref{thm:pair}: three counts of factors.} The densities of the laws of $G_1\cup G_2$, $G_1$ and $G_2$ with respect to the uniform laws are proportional to $Z_{d_1}(G_1\cup G_2)$, $Z_{d_2}(G_1^{\mathsf c})$ and $Z_{d_1}(G_2^{\mathsf c})$, where $G^{\mathsf c}$ is the complement of $G$. All three are controlled by Theorem~\ref{thm:number}.

\emph{Theorem~\ref{thm:fixed}: merge two factors.} The union of the largest factor and of another one is a graph $H$ of degree at least $(N-1)/r$. For typical $H$ the number of ways to split it is given by Theorem~\ref{thm:host}, and the atypical $H$ are again too rare to matter. This gives an induction on $r$.

The arguments are short because the difficult estimates are in the earlier articles. Those articles are preprints that have not been refereed; the statements we use are listed in Section~\ref{sec:imported} and, for odd $N$, in Sections~\ref{ss:oddimports} and~\ref{ss:oddlocal}. The comparison of consecutive degrees goes back to Mira \cite[Appendix~B]{Mira}, who treats Latin squares, and the auxiliary functions used for the lower bound come from \DHo{Section~14}. We have not checked the proofs of \cite{Mira}, and we use none of its statements. The treatment of the atypical graphs follows \cite{RF}.

\subsection{What remains}\label{ss:remains}
In the conjecture of Hasheminezhad and McKay, the number of factors may tend to infinity; this article adds nothing to what is known in that case. We give no speed of convergence. These and other questions are discussed in Section~\ref{sec:questions}.

\subsection{Organisation}
Section~\ref{sec:statements} states three further theorems and two corollaries. Section~\ref{sec:imported} lists what is used from the earlier articles. Sections~\ref{sec:mean}, \ref{sec:minorant} and~\ref{sec:conclusion} prove Theorems~\ref{thm:union}, \ref{thm:count} and~\ref{thm:factors}. Theorem~\ref{thm:host} is proved in Section~\ref{sec:hosts} for even $N$ and in Section~\ref{sec:oddhosts} for odd $N$, Theorems~\ref{thm:pair} and~\ref{thm:number} in Sections~\ref{sec:large} and~\ref{sec:pairs}, and Theorem~\ref{thm:fixed} in Section~\ref{sec:fixed}. Section~\ref{sec:hamilton} proves Theorem~\ref{thm:hamilton}, and Section~\ref{sec:consequences} the corollaries. Section~\ref{sec:questions} contains open questions, and Section~\ref{sec:formal} describes the formal verification.

\section{Further statements}\label{sec:statements}

\subsection{Notation}
All graphs are simple and have the labelled vertex set $[N]$. We put $D=N-1$ and $b=\lfloor N^{1/200}\rfloor$; the exponent $1/200$ comes from \cite{BD} and has no special meaning. For $0\le s\le D$ with $Ns$ even, the set $\Reg_s$ of the $s$-regular graphs is not empty; $\mu_s$ is the uniform law on it, and $\E_s$ is the expectation under $\mu_s$. The numbers $c$, $W(s)$ and $B(s,d)$ are those of \eqref{eq:B}. The complement of $G$ is $\cG$. The graph $G\setminus F$ is $G$ with the edges of $F$ removed. Limits are taken as $N\to\infty$, unless stated otherwise. Whenever we speak of $d$-regular graphs on $[N]$ or of $d$-factors, $Nd$ is supposed to be even; for odd $N$ all the degrees are even.

\subsection{Factors of bounded degrees}
Let $\aaa=(a_1,\dots,a_m)$, $m\ge1$, be a list of positive integers such that every $Na_i$ is even, with sum $s=a_1+\dots+a_m\le D$. We call such a list \emph{admissible}. (If $N$ is odd, all the $a_i$ are even.) An \emph{$\aaa$-tuple} is an $m$-tuple $(F_1,\dots,F_m)$ of pairwise disjoint graphs on $[N]$ in which $F_i$ is $a_i$-regular; its union is in $\Reg_s$. For $G\in\Reg_s$ let $T_\aaa(G)$ be the number of $\aaa$-tuples with union $G$. When $\aaa=(1,\dots,1)$ has $d$ entries, $T_\aaa=\Col$ on $\Reg_d$. Put
\begin{equation}\label{eq:M}
 u(a)=-\frac14+\frac1{12a},\qquad
 M_\aaa=c^{\,m-1}\,\frac{W(s)}{\prod_{i=1}^mW(a_i)}\,\exp\Bigl(\frac1N\sum_{i=1}^mu(a_i)\Bigr).
\end{equation}
Since $W(1)=1$ and $u(1)=-\frac16$, this is the number $M_d$ of \eqref{eq:Md} when $\aaa$ consists of $d$ ones.

\begin{maintheorem}\label{thm:factors}
Fix $\Delta\ge1$. All lists below are admissible with $a_i\le\Delta$ for every $i$.
\begin{enumerate}
\item[(i)] As $N\to\infty$, $\E_sT_\aaa=(1+o(1))\,M_\aaa$, uniformly over all these lists.
\item[(ii)] For every $\eps>0$ there is $D_0=D_0(\Delta,\eps)$ such that, for every $N$ and every list with $D_0\le s\le N-1-b$, there are $\aaa$-tuples, the law $\nu_\aaa$ of the union of a uniform $\aaa$-tuple satisfies $\TV(\nu_\aaa,\mu_s)\le\eps$, and
\[
 \E_s\Bigl|\frac{T_\aaa}{M_\aaa}-1\Bigr|\le\eps .
\]
\end{enumerate}
\end{maintheorem}

The number $m$ of factors is not bounded, and the degrees $a_i$ may be mixed in any way. For instance, for $N$ odd, the union of $k\to\infty$ disjoint $2$-factors, chosen uniformly, is close to a uniform $2k$-regular graph if $2k\le N-1-b$. When all the $a_i$ are $1$, Theorems~\ref{thm:union} and~\ref{thm:count} show that the condition $s\le N-1-b$ can be removed. For other lists with $s>N-1-b$ we prove only~(i).

\subsection{Factors of dense graphs}
Write $\norm\cdot$ for the operator norm, $\mathbf J$ for the all-ones matrix, $I$ for the identity matrix and $\Pi=\mathbf J/N$. For constants $c_0>0$ and $0<\delta<\frac1{10}$, let $\Hcl_N(c_0,\delta)$ be the set of the regular graphs $G$ on $[N]$, with adjacency matrix $A$ and degree $g$, such that
\begin{equation}\label{eq:host}
 g\ge c_0N\qquad\text{and}\qquad\Bigl\lVert\frac Ag-\Pi\Bigr\rVert\le N^{-\delta}.
\end{equation}

\begin{maintheorem}\label{thm:host}
Fix $c_0>0$ and $0<\delta<\frac1{10}$. As $N\to\infty$,
\[
 Z_d(G)=(1+o(1))\,B(g,d),
\]
uniformly over the graphs $G\in\Hcl_N(c_0,\delta)$, where $g$ is the degree of $G$, and over the integers $d$ with $1\le d\le g-1$ and $Nd$ even.
\end{maintheorem}

Asymptotic formulas for the number of factors of dense graphs are not new. McKay \cite[Theorem~3]{McK}, Gao, Isaev and McKay \cite[Theorem~5.1]{GIM} and Isaev, McKay, Southwell and Zhukovskii \cite[Theorem~3.1 and Corollary~3.2]{IMSZ} treat large classes of hosts, which need not be pseudorandom, when $d$ and $g-d$ are large compared with $N/\log N$, or of this order; see also \cite[Theorem~C]{FL}. The theorem of Isaev and McKay \cite[Theorem~1.2]{IM} allows $d$ and $g-d$ to be any power of $N$, and for regular pseudorandom hosts it gives the formula above, for even and odd $N$ \cite[Theorem~2]{RF}. So in substance Theorem~\ref{thm:host} is not new for $N^\sigma\le d\le g-N^\sigma$, if \cite[Theorem~1.2]{IM} is admitted. Its proof does not use these works, it covers all degrees $1\le d\le g-1$, and it has been verified formally.

\subsection{Cycles of a random Hamiltonian decomposition}
Let now $N=2n+1$. An \emph{ordered Hamiltonian decomposition} of a $2j$-regular graph $G$ is a $j$-tuple of pairwise disjoint Hamilton cycles with union $G$. Let $\HD_j(G)$ be the number of them, let $H(G)$ be the number of Hamilton cycles of $G$, and put
\[
 z_i=\E_{2i}H,\qquad P_j=\prod_{i=1}^jz_i .
\]

\begin{maintheorem}\label{thm:hamilton}
For every $\eps>0$ there is $n_0$ such that the following holds for all $n\ge n_0$, with $N=2n+1$.
\begin{enumerate}
\item[(i)] Let $J\subset\{1,\dots,n\}$ be a fixed set with $b\le|J|\le n-b$. In a uniform ordered Hamiltonian decomposition of $K_N$, the union of the cycles whose numbers are in $J$ has a law at total variation distance at most $\eps$ from $\mu_{2|J|}$.
\item[(ii)] For every $j$ with $b\le j\le n-b$, all but a proportion at most $\eps$ of the $2j$-regular graphs $G$ on $[N]$ satisfy $|\HD_j(G)/P_j-1|\le\eps$.
\end{enumerate}
\end{maintheorem}

For bounded $j$, contiguity results on unions of random Hamilton cycles go back to Kim and Wormald \cite{KW}, of whose article we have seen only the abstract. Part~(i) is the analogue of \OF{Corollary~C}. It concerns decompositions of the whole graph $K_N$. It does \emph{not} say that the union of $j$ disjoint Hamilton cycles, chosen uniformly among the $j$-tuples of disjoint Hamilton cycles, is close to uniform: this would require the mean of $\HD_j$, which we do not know for large $j$. For the same reason, (ii) is a statement in probability and not in $L^1$, and $P_j$ is not claimed to be asymptotic to $\E_{2j}\HD_j$.

\subsection{Three ways of choosing the matchings}
In this article ``uniform'' refers to a joint conditioning: every $d$-tuple of disjoint matchings has the same probability. One can also choose the matchings \emph{successively}, each one uniformly among the perfect matchings of $K_N$ that are disjoint from the previous ones. (If there are none the procedure stops, and we give an arbitrary fixed value to the result.) This is another law, since the number of choices for a matching depends on the previous ones. A third possibility is to take the first $d$ matchings of a uniform ordered one-factorization of $K_N$. Combined with two results of \cite{OF}, Theorem~\ref{thm:union} gives the following.

\begin{maincorollary}\label{cor:models}
Let $N\to\infty$ through the even integers and let $d=d(N)$ be such that $d\to\infty$ and $N-1-d\to\infty$. Consider the laws of
\begin{enumerate}
\item[(a)] a uniform $d$-tuple of pairwise disjoint perfect matchings of $K_N$,
\item[(b)] the first $d$ matchings of a uniform ordered one-factorization of $K_N$,
\item[(c)] $d$ perfect matchings of $K_N$ chosen successively.
\end{enumerate}
The total variation distance between any two of these laws on $d$-tuples tends to $0$. In particular, in each of the three models the law of the union is at distance $o(1)$ from $\mu_d$.
\end{maincorollary}

What is new here concerns (a); the comparison of (b) with (c) is \OF{Theorem~B}.

\subsection{Contiguity}
\begin{maincorollary}\label{cor:contiguity}
Let $3\le d(N)\le N-3$ for every even $N\ge6$, and let $A_N$ be a set of $d(N)$-regular graphs on $[N]$. As $N\to\infty$ through the even integers, $\nu_{d(N)}(A_N)\to1$ if and only if $\mu_{d(N)}(A_N)\to1$.
\end{maincorollary}

This is Conjecture~1.6 of \cite{HLMPW}. The proof combines Theorem~\ref{thm:union} with the classical theorem for fixed $d$, in the form in which it is quoted in \cite[Theorem~2.2]{HLMPW}.

\section{Results used from the earlier articles}\label{sec:imported}

We list every statement from \cite{BD,DH,HDa,OF} that is used, except for those needed only in the case of odd $N$, which are in Section~\ref{sec:oddhosts}. Their proofs are not repeated.

\subsection{Factorizations of the complete graph}
The numbers $R(d_1,\dots,d_r)$ and $\Phi(d_1,\dots,d_r)$ are those of Section~\ref{ss:counting}; here $N$ may be even or odd, and the integers $d_i\ge1$ have sum $D$, with every $Nd_i$ even.

\begin{proposition}[{\BD{Theorem~A, case~(i)}}]\label{in:complete}
Fix $\Delta\ge1$. As $N\to\infty$,
\[
 R(d_1,\dots,d_r)=\Phi(d_1,\dots,d_r)\exp\Bigl(\frac1N\sum_{i=1}^ru(d_i)+o(1)\Bigr),
\]
uniformly over the lists as above in which at most two degrees are larger than $\Delta$, whatever their values. The term $o(1)$ depends only on $\Delta$ and $N$.
\end{proposition}

For $r=2$ one has $R(s,D-s)=|\Reg_s|$, since a graph determines its complement. Proposition~\ref{in:complete} gives, because $|u|\le\frac14$, that uniformly for $1\le s\le D-1$ with $Ns$ even
\begin{equation}\label{eq:regular}
 |\Reg_s|=(1+o(1))\,B(D,s) .
\end{equation}
(This is \BD{Proposition~3.3}. The enumeration of regular graphs is due to McKay and Wormald \cite{MWdense,MW} and to Liebenau and Wormald \cite{LW}.)

\subsection{The number of factors of a random regular graph}
Recall that $Z_a(G)$ is the number of $a$-factors of $G$. For a $j$-regular graph $G$ put
\[
 X_{j,a}(G)=\frac{Z_a(G)}{B(j,a)\,\e^{u(a)/N}} .
\]

\begin{proposition}[{\BD{Theorem~3.2}, first bound}]\label{in:local}
There is an absolute constant $\omega>0$ and, for every $\Delta\ge1$, there are $C$ and $N_0$ such that, for $N\ge N_0$, all $b\le j\le D$ and all $1\le a\le\Delta$ with $Nj$ and $Na$ even,
\[
 \E_j|X_{j,a}-1|\le C\,j^{-1-\omega}.
\]
\end{proposition}

\subsection{Second moment for small degrees}
\begin{proposition}[{\BD{Proposition~5.6}}]\label{in:second}
Uniformly over the admissible lists $\aaa$ with $3\le s\le N^{1/100}$, without any bound on the $a_i$, the function $g=T_\aaa\prod_iW(a_i)/(c^{\,m-1}W(s))$ satisfies
\[
 \E_sg=1+o(1),\qquad \log\E_sg^2\le\frac1{3(s-1)}+o(1).
\]
\end{proposition}

\subsection{Dense graphs}
For Theorem~\ref{thm:union} we need the following special case of \DHo{Theorem~A(iii)}.

\begin{proposition}[{\DHo{Theorem~A(iii)} with $c_0=\frac12$, $\delta=\frac1{20}$}]\label{in:dense}
Let $N\to\infty$ through the even integers. Uniformly over the graphs $G\in\Hcl_N(\frac12,\frac1{20})$, with degree $d$ and adjacency matrix $A$,
\[
 \Col(G)=(1+o(1))\,c^{\,d-1}\,W(d)\,\exp\Bigl(-\frac d{6N}+(d-1)\gamma_*\Bigr),\qquad
 \gamma_*=\sum_{l\ge3}\frac{\tr M_*^l}{2l}-\frac{q^2}{4N},
\]
where $q=\frac Nd-1$ and $M_*=\frac{\mathbf J-I}{N-1}-\frac Ad$.
\end{proposition}

For Theorem~\ref{thm:host} with $N$ even we need three intermediate results of \cite{DH}. In the rest of this subsection $N$ is even; what is used for odd $N$ is stated in Section~\ref{ss:oddimports}. Fix $c_0>0$ and $0<\delta<\frac1{10}$, and put
\[
 \beta=\bigl\lceil N^{\delta/10^7}\bigr\rceil .
\]
For $1\le l\le D$ let $\zeta_l=\E_lZ_1$ be the mean number of perfect matchings of a uniform $l$-regular graph, and let $Q_l=\prod_{i=1}^l\zeta_i$, $Q_0=1$. For a graph $G$ on $[N]$ of degree $g$ let $\mathcal S_l(G)$ be the set of its $l$-factors, so that $|\mathcal S_l(G)|=Z_l(G)$. For $N$ large and every $G\in\Hcl_N(c_0,\delta)$, no set $\mathcal S_l(G)$ with $0\le l\le g$ is empty \DHo{Lemma~7.3}. Let $\zeta^*_l(G)$ be the mean of $Z_1(H)$ for $H$ uniform in $\mathcal S_l(G)$.

\begin{proposition}[{\DHo{Propositions~5.1 and~10.2, Section~13.3}}]\label{in:host}
Let $N\to\infty$ through the even integers.
\begin{enumerate}
\item[(i)] Uniformly over $G\in\Hcl_N(c_0,\delta)$, with degree $g=pN$, and over $1\le k\le2N^{\delta/10^6}$,
\[
 Z_k(G)=\frac{(Nk-1)!!}{k!^{\,N}}\;p^{Nk/2}\exp\Bigl(\frac14+\frac1{4p}-\frac{(k-1)^2}{4p}+o(1)\Bigr).
\]
\item[(ii)] For $G\in\Hcl_N(c_0,\delta)$ of degree $g$ put $\lambda(G)=Z_1(G)/\zeta_g$. Uniformly over these $G$,
\[
 \sum_{l=\beta}^{g}\Bigl|\frac{\zeta^*_l(G)}{\lambda(G)\,\zeta_l}-1\Bigr|=o(1).
\]
\item[(iii)] Uniformly for $c_0N\le l\le N-1$, $Q_l=(1+o(1))\,c^{\,l-1}\,W(l)\,\e^{-l/(6N)}$.
\end{enumerate}
\end{proposition}
Proposition~10.2 of \cite{DH} is stated for a host $G\in\Hcl_N(c_0,\delta)$, without the word ``uniformly''. Uniformity follows: for every $N$ the class is finite, and one can apply the statement to a graph of this class for which the sum in (ii) is largest.

In \cite{DH} the threshold in~(ii) is $\lceil N^\kappa\rceil$ for a fixed $\kappa<\min(\frac1{200},\delta/(2\cdot10^6))$; we take $\kappa=\delta/10^7$. Part~(iii) is obtained there at the end of the proof of \DHo{Theorem~A(iii)}. The important point in~(ii) is that $\lambda(G)$ does not depend on $l$.

\subsection{Hamiltonian decompositions}
The next statement is used only for Theorem~\ref{thm:hamilton}, with the notation introduced before it.

\begin{proposition}[{\HDa{(11.2), Propositions~5.4 and~6.1}}]\label{in:hamilton}
Let $N=2n+1$ and $n\to\infty$.
\begin{enumerate}
\item[(i)] $\HD_n(K_N)=(1+o(1))\,P_n$.
\item[(ii)] $\displaystyle\sum_{i=b}^{n}\E_{2i}\Bigl|\frac H{z_i}-1\Bigr|=o(1)$.
\item[(iii)] $\displaystyle\E_{2b}\Bigl(\frac{\HD_b}{P_b}-1\Bigr)^2=o(1)$.
\end{enumerate}
\end{proposition}

In \HDa{Proposition~5.4} the terms of the sum~(ii) are shown to be $O(i^{-3/2}+N^{-2})$, uniformly.

\subsection{Random choices inside \texorpdfstring{$K_N$}{KN}}
The following two statements are used only for Corollary~\ref{cor:models}.

\begin{proposition}[{\OF{Theorem~B and Corollary~C}}]\label{in:OF}
Let $N\to\infty$ through the even integers, let $d=d(N)$ and suppose that $N-1-d\to\infty$.
\begin{enumerate}
\item[(i)] The laws (b) and (c) of Corollary~\ref{cor:models} are at total variation distance $o(1)$.
\item[(ii)] If moreover $d\to\infty$, the law of the union of the first $d$ matchings of a uniform ordered one-factorization of $K_N$ is at total variation distance $o(1)$ from $\mu_d$.
\end{enumerate}
\end{proposition}

When $d<b$ or $N-1-d<b$, the proofs in \cite{OF} use in addition a theorem of Gao \cite{Gao}.

\section{From the law to the count, and the mean}\label{sec:mean}

\begin{lemma}\label{lem:law}
Let $\mathcal L$ be a nonempty finite set with a map $U:\mathcal L\to\Reg_s$, and for $G\in\Reg_s$ let $T(G)$ be the number of elements of $\mathcal L$ that are sent to $G$. Let $\nu$ be the law of $U(x)$ for a uniform $x\in\mathcal L$. Then $\nu$ has density $T/\E_sT$ with respect to $\mu_s$, and
\[
 \TV(\nu,\mu_s)=\frac12\,\E_s\Bigl|\frac T{\E_sT}-1\Bigr| .
\]
\end{lemma}
\begin{proof}
We have $\nu(G)=T(G)/|\mathcal L|$ and $|\mathcal L|=\sum_GT(G)=|\Reg_s|\,\E_sT$. Hence $\nu(G)=\mu_s(G)\,T(G)/\E_sT$, and $\TV(\nu,\mu_s)=\frac12\sum_G|\nu(G)-\mu_s(G)|$.
\end{proof}

We use this lemma when $\mathcal L$ is a set of tuples of disjoint graphs and $U$ is the union of the graphs of a tuple, or of some of them. Then $T(G)$ is a number of partitions of $G$. The next lemma allows us to replace the mean by any convenient positive constant.

\begin{lemma}\label{lem:renorm}
In the situation of Lemma~\ref{lem:law}, except that $\mathcal L$ may be empty, suppose that $M>0$ and $\E_s|T/M-1|\le\eta$ with $\eta\le\frac12$. Then $\E_sT\ge M/2$, the set $\mathcal L$ is not empty, and
\[
 \E_s\Bigl|\frac T{\E_sT}-1\Bigr|\le4\eta,\qquad \TV(\nu,\mu_s)\le2\eta .
\]
\end{lemma}
\begin{proof}
Let $r=\E_sT/M$. Then $|r-1|\le\eta$, so $r\ge\frac12$. Moreover
\[
 \Bigl|\frac T{\E_sT}-1\Bigr|=\frac1r\Bigl|\Bigl(\frac TM-1\Bigr)+(1-r)\Bigr|\le2\Bigl(\Bigl|\frac TM-1\Bigr|+\eta\Bigr),
\]
and the mean of the right side is at most $4\eta$. The last claim follows from Lemma~\ref{lem:law}.
\end{proof}

We write $f_\aaa=T_\aaa/M_\aaa$. By these lemmas, Theorems~\ref{thm:union}, \ref{thm:count}(ii) and~\ref{thm:factors}(ii) all follow from upper bounds for $\E_s|f_\aaa-1|$.

\begin{proof}[Proof of Theorem~\ref{thm:factors}(i) and of Theorem~\ref{thm:count}(i)]
Theorem~\ref{thm:count}(i) is the case $\Delta=1$ of Theorem~\ref{thm:factors}(i). Let $\aaa$ be an admissible list with $a_i\le\Delta$.

\emph{Case $s<D$.} Given an $\aaa$-tuple with union $G$, add the graph $\cG$, which is $(D-s)$-regular. This is a bijection from the $\aaa$-tuples to the partitions counted by $R(a_1,\dots,a_m,D-s)$; the number $N(D-s)$ is even because $N(N-1)$ and $Ns$ are. In the list $(a_1,\dots,a_m,D-s)$ at most one degree is larger than $\Delta$. By Proposition~\ref{in:complete},
\[
 |\Reg_s|\,\E_sT_\aaa=R(a_1,\dots,a_m,D-s)=c^{\,m}\,\frac{W(D)}{W(D-s)\prod_iW(a_i)}\exp\Bigl(\frac1N\sum_{i=1}^mu(a_i)+\frac{u(D-s)}N+o(1)\Bigr).
\]
Here $u(D-s)/N=O(1/N)$. By \eqref{eq:regular}, $|\Reg_s|=(1+o(1))\,c\,W(D)/(W(s)W(D-s))$. The quotient is $(1+o(1))\,M_\aaa$.

\emph{Case $s=D$.} The only graph in $\Reg_D$ is $K_N$, so $\E_sT_\aaa=R(a_1,\dots,a_m)$, and Proposition~\ref{in:complete} applied to this list gives $(1+o(1))M_\aaa$.

In both cases the error term depends only on $\Delta$ and $N$.
\end{proof}

\section{A lower bound, built one factor at a time}\label{sec:minorant}

Fix $\Delta\ge1$. In this section we construct, for $b\le s\le D-b$, a function $h$ on $\Reg_s$ with $0\le h\le\min(1,f_\aaa)$ and $\E_sh=1-o(1)$.

\subsection{Removing a uniform factor}
Let $1\le a\le\Delta$ and $a<j\le D$ with $Na$ and $Nj$ even, and put $k=j-a$. For $G\sim\mu_j$, let $F$ be a uniform $a$-factor of $G$, and let $\kappa$ be the law of $G\setminus F$, a graph in $\Reg_k$. If $G$ has no $a$-factor nothing is produced, so $\kappa$ may have total mass smaller than $1$. Put
\[
 \eta_1=\E_j|X_{j,a}-1|,\qquad \eta_2=\E_{D-k}|X_{D-k,a}-1| .
\]

\begin{lemma}\label{lem:kernel}
If $a<D-k$ and $\eta_1,\eta_2\le\frac12$, then $\displaystyle\sum_{K\in\Reg_k}|\kappa(K)-\mu_k(K)|\le4\eta_1+4\eta_2$.
\end{lemma}
\begin{proof}
Consider the set $\mathcal P$ of the pairs $(G,F)$ with $G\in\Reg_j$ and $F$ an $a$-factor of $G$. Since $\eta_1\le\frac12$, the mean $\zeta=\E_jZ_a$ is positive, and as in Lemma~\ref{lem:renorm}, $\E_j|Z_a/\zeta-1|\le4\eta_1$. Let $\tau$ be the law of $G\setminus F$ for a uniform pair $(G,F)\in\mathcal P$. Under this uniform choice a pair has probability $1/|\mathcal P|=1/(|\Reg_j|\,\zeta)$, and in the definition of $\kappa$ it has probability $1/(|\Reg_j|\,Z_a(G))$. Hence
\[
 \sum_K|\kappa(K)-\tau(K)|\le\sum_{(G,F)\in\mathcal P}\frac1{|\Reg_j|}\Bigl|\frac1{Z_a(G)}-\frac1\zeta\Bigr|\le\E_j\Bigl|\frac{Z_a}\zeta-1\Bigr|\le4\eta_1 .
\]

The map $(G,F)\mapsto(G\setminus F,F)$ is a bijection from $\mathcal P$ to the set of the pairs $(K,F)$ with $K\in\Reg_k$ and $F$ an $a$-factor of $K^{\mathsf c}$. So $\tau(K)$ is proportional to $Z_a(K^{\mathsf c})$. When $K\sim\mu_k$, the graph $K^{\mathsf c}$ has the law $\mu_{D-k}$. Therefore $\tau$ has the density $Z_a(K^{\mathsf c})/\E_{D-k}Z_a$ with respect to $\mu_k$, and
\[
 \sum_K|\tau(K)-\mu_k(K)|=\E_{D-k}\Bigl|\frac{Z_a}{\E_{D-k}Z_a}-1\Bigr|\le4\eta_2
\]
in the same way. Add the two inequalities.
\end{proof}

\subsection{One step}
\begin{lemma}\label{lem:step}
Let $\aaa'$ be an admissible list with sum $k$, let $\aaa=(a,\aaa')$ be an admissible list with sum $j=k+a$, where $a\le\Delta$, and let $\eta_1,\eta_2$ be as above, with $a<D-k$ and $\eta_1,\eta_2\le\frac12$. Let $h'$ be a function on $\Reg_k$ with $0\le h'\le\min(1,f_{\aaa'})$. Define, for $G\in\Reg_j$,
\[
 h(G)=w(G)\,\frac1{Z_a(G)}\sum_Fh'(G\setminus F),\qquad w(G)=\bigl(1-|X_{j,a}(G)-1|\bigr)^+,
\]
where $F$ runs over the $a$-factors of $G$, and $h(G)=0$ if $Z_a(G)=0$. Then
\[
 0\le h\le\min(1,f_\aaa)\qquad\text{and}\qquad\E_jh\ge\E_kh'-5\eta_1-4\eta_2 .
\]
\end{lemma}
\begin{proof}
Clearly $0\le h\le1$. By the definitions \eqref{eq:M} and \eqref{eq:B},
\[
 M_\aaa=M_{\aaa'}\,B(j,a)\,\e^{u(a)/N} .
\]
Choosing the first factor first, $T_\aaa(G)=\sum_FT_{\aaa'}(G\setminus F)$. Hence, if $Z_a(G)>0$,
\[
 f_\aaa(G)=\frac{\sum_Ff_{\aaa'}(G\setminus F)}{B(j,a)\,\e^{u(a)/N}}=X_{j,a}(G)\,\frac1{Z_a(G)}\sum_Ff_{\aaa'}(G\setminus F) .
\]
Since $0\le w\le X_{j,a}$ and $h'\le f_{\aaa'}$, this gives $h\le f_\aaa$. If $Z_a(G)=0$ then $h(G)=0\le f_\aaa(G)$.

For the mean, $1-w\le|X_{j,a}-1|$, and the average of $h'(G\setminus F)$ over $F$ is at most $1$. So
\[
 \E_jh\ge\sum_K\kappa(K)\,h'(K)-\eta_1\ge\E_kh'-(4\eta_1+4\eta_2)-\eta_1 ,
\]
by Lemma~\ref{lem:kernel} and $0\le h'\le1$.
\end{proof}

\subsection{All the steps}
\begin{proposition}\label{prop:minorant}
There is $\theta_N\to0$, depending only on $\Delta$ and $N$, with the following property. For every admissible list $\aaa$ with $a_i\le\Delta$ for all $i$ and $b\le s\le D-b$, there is a function $h$ on $\Reg_s$ with $0\le h\le\min(1,f_\aaa)$ and $\E_sh\ge1-\theta_N$.
\end{proposition}
\begin{proof}
It suffices to treat large $N$: for the other values of $N$ take $\theta_N=1$ and $h=0$. So let $N$ be large. The functions $T_\aaa$ and the numbers $M_\aaa$ do not change when the entries of $\aaa$ are permuted.

\emph{The start.} Among the sublists of $\aaa$ with sum at least $b$, let $\mathbf e$ be one with the least number of entries, and let $s_0$ be its sum. Removing one entry gives a sum smaller than $b$, so $b\le s_0<b+\Delta\le N^{1/100}$. Let $g$ be the function of Proposition~\ref{in:second} for the list $\mathbf e$. As $b\to\infty$, that proposition gives $\E_{s_0}g=1+o(1)$ and $\E_{s_0}g^2\le1+o(1)$, hence
\[
 \E_{s_0}|g-1|\le\bigl(\E_{s_0}g^2-2\,\E_{s_0}g+1\bigr)^{1/2}=o(1).
\]
Moreover $f_{\mathbf e}=g\exp(-\frac1N\sum u(e_i))$, where $\mathbf e=(e_1,e_2,\dots)$. The sum has at most $s_0$ terms, each at most $\frac14$ in absolute value, so the exponential is $1+O(s_0/N)$. Therefore $\E_{s_0}|f_{\mathbf e}-1|=o(1)$. Let $h_0=\min(1,f_{\mathbf e})$; then $\E_{s_0}h_0\ge1-\E_{s_0}|f_{\mathbf e}-1|=1-o(1)$.

\emph{The chain.} Add the other entries of $\aaa$ one at a time, and apply Lemma~\ref{lem:step} at each step. Consider the step from the sum $k$ to the sum $j=k+a$, where $s_0\le k<j\le s$. We have $j\ge b$, and $D-k\ge D-s+1>b$. For $N$ large $b>\Delta\ge a$, so that $a<D-k$. Proposition~\ref{in:local} at the degrees $j$ and $D-k$ gives
\[
 \eta_1\le C\,j^{-1-\omega},\qquad\eta_2\le C\,(D-k)^{-1-\omega},
\]
and both are at most $\frac12$ for $N$ large. Here $N(D-k)$ is even because $ND$ and $Nk$ are. In the successive steps the degrees $j$ are distinct, and so are the degrees $D-k$. All of them are at least $b$. So the total loss is at most
\[
 9\,C\sum_{i\ge b}i^{-1-\omega},
\]
which tends to $0$ and depends only on $\Delta$ and $N$. The function obtained at the last step has the required properties.
\end{proof}

\section{Proof of Theorems \ref{thm:union}, \ref{thm:count} and \ref{thm:factors}}\label{sec:conclusion}

\begin{lemma}\label{lem:L1}
Let $f\ge0$ and $h$ be random variables with $h\le\min(1,f)$, $\E f\le1+\delta$ and $\E h\ge1-\theta$. Then $\E|f-1|\le\delta+2\theta$.
\end{lemma}
\begin{proof}
We have $|f-1|\le|f-h|+|h-1|=(f-h)+(1-h)$. Take expectations.
\end{proof}

\subsection{Degrees up to \texorpdfstring{$N-1-b$}{N-1-b}}
\begin{proposition}\label{prop:L1}
For every $\Delta\ge1$ and $\eps>0$ there is $D_0$ such that $\E_s|f_\aaa-1|\le\eps$ for every $N$ and every admissible list $\aaa$ with $a_i\le\Delta$ for all $i$ and $D_0\le s\le N-1-b$.
\end{proposition}
\begin{proof}
Since $N>s\ge D_0$, we may assume that $N$ is as large as we like, by taking $D_0$ large.

\emph{Case $s\le N^{1/100}$.} Let $g$ be the function of Proposition~\ref{in:second}, which applies as soon as $D_0\ge3$. It gives
\[
 \E_s(g-1)^2=\E_sg^2-2\,\E_sg+1\le\exp\Bigl(\frac1{3(s-1)}+o(1)\Bigr)-1+o(1),
\]
where $o(1)$ refers to $N\to\infty$ and is uniform in $\aaa$. This is as small as we like if $D_0$ is large. As in the proof of Proposition~\ref{prop:minorant}, $f_\aaa=(1+O(s/N))\,g$. The Cauchy--Schwarz inequality gives the claim.

\emph{Case $s>N^{1/100}$.} Then $b\le s\le D-b$. By Theorem~\ref{thm:factors}(i), $\E_sf_\aaa\le1+\delta_N$ with $\delta_N\to0$ depending only on $\Delta$ and $N$. Proposition~\ref{prop:minorant} and Lemma~\ref{lem:L1} give $\E_s|f_\aaa-1|\le\delta_N+2\theta_N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:factors}(ii)]
Apply Proposition~\ref{prop:L1} with $\min(\eps,1)/2$ in place of $\eps$, and then Lemma~\ref{lem:renorm}.
\end{proof}

By Lemma~\ref{lem:renorm}, the number $T_\aaa$ is also concentrated around its own mean: $\E_s|T_\aaa/\E_sT_\aaa-1|\le2\eps$ under the conditions of Theorem~\ref{thm:factors}(ii), if $\eps\le1$.

\subsection{Matchings: degrees larger than \texorpdfstring{$N-1-b$}{N-1-b}}
\begin{proposition}\label{prop:large}
As $N\to\infty$ through the even integers, $\Col(G)=(1+o(1))\,M_d$, uniformly over all $d$ with $N-1-b\le d\le N-1$ and over \emph{all} $d$-regular graphs $G$ on $[N]$.
\end{proposition}
\begin{proof}
Let $t=N-1-d\le b$, let $A$ be the adjacency matrix of $G$ and $A'$ that of $\cG$, which is $t$-regular. Then $A=\mathbf J-I-A'$. All these matrices commute with $\mathbf J$, and $A/d-\Pi$ vanishes on the constant vectors. On the vectors of zero sum $A$ acts as $-I-A'$. Since $\norm{A'}\le t$,
\[
 \Bigl\lVert\frac Ad-\Pi\Bigr\rVert\le\frac{t+1}d .
\]
For $N$ large we have $d\ge N/2$ and $(t+1)/d\le2(b+1)/N\le N^{-1/20}$, so Proposition~\ref{in:dense} applies to $G$. It remains to show that $(d-1)\gamma_*=o(1)$.

From $(\mathbf J-I)/(N-1)=\Pi-(I-\Pi)/(N-1)$ we get
\[
 M_*=-\Bigl(\frac Ad-\Pi\Bigr)-\frac{I-\Pi}{N-1},\qquad\text{so}\qquad \norm{M_*}\le\frac{t+1}d+\frac1{N-1}\le\rho:=\frac{t+2}d .
\]
For $N$ large $\rho\le\frac12$. Since $|\tr M_*^l|\le N\rho^{\,l}$,
\[
 (d-1)\sum_{l\ge3}\frac{|\tr M_*^l|}{2l}\le\frac{dN}6\sum_{l\ge3}\rho^{\,l}\le\frac{dN\rho^3}3=\frac{N(t+2)^3}{3d^2}\le\frac{4(b+2)^3}{3N}=o(1).
\]
Finally $q=N/d-1=(t+1)/d$, and $(d-1)q^2/(4N)\le(t+1)^2/(4dN)=o(1)$. All bounds are uniform in $G$ and $d$, and $c^{\,d-1}W(d)\e^{-d/(6N)}=M_d$.
\end{proof}

\subsection{End of the proof}
\begin{proof}[Proof of Theorem~\ref{thm:count}(ii) and of Theorem~\ref{thm:union}]
Let $0<\eps\le1$. It suffices to find $D_0$ such that $\E_d|\Col/M_d-1|\le\eps/4$ for all $d\ge D_0$ and all even $N>d$: then Lemma~\ref{lem:renorm}, applied with $\eta=\eps/4$, gives all the claims. If $d\le N-1-b$, this is Proposition~\ref{prop:L1} with $\Delta=1$. If $d>N-1-b$, then $N>d\ge D_0$ is large when $D_0$ is large, and Proposition~\ref{prop:large} gives $|\Col(G)/M_d-1|\le\eps/4$ for every $G\in\Reg_d$.
\end{proof}

\begin{remark}\label{rem:typical}
For matchings and $b\le d\le N-1-b$ one can also start from \DHo{Theorem~C}, which gives $\Col/P\to1$ in probability, where $P$ is the product over $1\le i\le d$ of the mean numbers of perfect matchings of uniform $i$-regular graphs. Since $P=(1+o(1))M_d$ (Lemma~\ref{lem:Q}), this and the mean give the convergence in $L^1$, because the functions are nonnegative. The proof above is not longer, and it applies to all factors of bounded degrees.
\end{remark}

\section{Factors of dense graphs: proof of Theorem \ref{thm:host} for even \texorpdfstring{$N$}{N}}\label{sec:hosts}

In this section $c_0$ and $\delta$ are fixed. We use the notation introduced before Proposition~\ref{in:host}. By the symmetry of \eqref{eq:B}, $B(g,d)=B(g,g-d)$. Lemmas~\ref{lem:hostid} and~\ref{lem:stirling} hold for all $N$ and will be used again for odd $N$; in the rest of the section $N$ is even.

\begin{lemma}\label{lem:hostid}
Let $G$ be a $g$-regular graph on $[N]$ and $1\le a\le l\le g$, and suppose that $\mathcal S_l(G)$ and $\mathcal S_{l-a}(G)$ are not empty. For $H$ uniform in $\mathcal S_l(G)$ let $\zeta^*_{l,a}(G)$ be the mean of $Z_a(H)$. Then
\[
 Z_l(G)\,\zeta^*_{l,a}(G)=Z_{l-a}(G)\,\zeta^*_{g-l+a,a}(G).
\]
In particular $Z_l(G)\,\zeta^*_l(G)=Z_{l-1}(G)\,\zeta^*_{g-l+1}(G)$.
\end{lemma}
\begin{proof}
The left side is the number of pairs $(H,F)$, where $H\in\mathcal S_l(G)$ and $F$ is an $a$-factor of $H$. The map $(H,F)\mapsto(H\setminus F,F)$ is a bijection from these pairs to the pairs $(H',F)$, where $H'\in\mathcal S_{l-a}(G)$ and $F$ is an $a$-factor of $G\setminus H'$. The map $H'\mapsto G\setminus H'$ is a bijection from $\mathcal S_{l-a}(G)$ to $\mathcal S_{g-l+a}(G)$. So the number of these pairs is also $Z_{l-a}(G)\,\zeta^*_{g-l+a,a}(G)$. For $a=1$, $\zeta^*_{l,1}=\zeta^*_l$.
\end{proof}

\begin{lemma}\label{lem:Q}
As $N\to\infty$ through the even integers, $Q_l=(1+o(1))\,M_l$, uniformly for $1\le l\le N-1$.
\end{lemma}
\begin{proof}
For $l\ge D/2$ this is Proposition~\ref{in:host}(iii) with $c_0=\frac13$. Let $1\le l<D/2$. Lemma~\ref{lem:hostid} for $G=K_N$ reads $|\Reg_i|\,\zeta_i=|\Reg_{i-1}|\,\zeta_{D-i+1}$. Multiply over $1\le i\le l$ and use $|\Reg_0|=1$:
\[
 |\Reg_l|\,Q_l\,Q_{D-l}=Q_D .
\]
Since $D-l\ge D/2$, the values of $Q_D$ and $Q_{D-l}$ are known, and \eqref{eq:regular} gives $|\Reg_l|$. Therefore
\[
 Q_l=(1+o(1))\,\frac{c^{\,D-1}\,W(D)\,\e^{-D/(6N)}}{c^{\,D-l-1}\,W(D-l)\,\e^{-(D-l)/(6N)}}\cdot\frac{W(l)\,W(D-l)}{c\,W(D)}=(1+o(1))\,c^{\,l-1}\,W(l)\,\e^{-l/(6N)} .\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:stirling}
Let $p=g/N$. As $N\to\infty$,
\[
 \frac{(Nk-1)!!}{k!^{\,N}}\;p^{Nk/2}\exp\Bigl(\frac14+\frac1{4p}-\frac{(k-1)^2}{4p}\Bigr)=(1+o(1))\,B(g,k),
\]
uniformly for $c_0N\le g\le N-1$ and $1\le k\le2N^{\delta/10^6}$ with $Nk$ even.
\end{lemma}
\begin{proof}
Since $\delta<\frac1{10}$, we have $k^3=o(N)$. By Taylor's formula,
\begin{align*}
 \log\frac{g!}{(g-k)!}&=\sum_{i=0}^{k-1}\log(g-i)=k\log g-\frac{k(k-1)}{2g}+O\Bigl(\frac{k^3}{g^2}\Bigr),\\
 \frac{g-k}2\log(g-k)-\frac g2\log g&=-\frac k2\log g+\frac{g-k}2\log\Bigl(1-\frac kg\Bigr)=-\frac k2\log g-\frac k2+\frac{k^2}{4g}+O\Bigl(\frac{k^3}{g^2}\Bigr).
\end{align*}
Add these two lines and multiply by $N$. With $p=g/N$, and since $Nk^3/g^2=o(1)$,
\[
 \log\frac{W(g)}{W(g-k)}=\frac{Nk}2(\log g-1)+\frac{2k-k^2}{4p}+o(1),
\]
so that
\[
 \log B(g,k)=\log c+\frac{Nk}2(\log g-1)+\frac{Nk}2\log k-N\log k!+\frac{2k-k^2}{4p}+o(1).
\]
On the other side, $(m-1)!!=m!/(2^{m/2}(m/2)!)=(1+O(1/m))\sqrt2\,(m/\e)^{m/2}$ for even $m$, by Stirling's formula. With $m=Nk$, the logarithm of the left side is
\[
 \frac12\log2+\frac{Nk}2\bigl(\log(Nk)-1\bigr)-N\log k!+\frac{Nk}2\log\frac gN+\frac14+\frac{1-(k-1)^2}{4p}+o(1).
\]
The two expressions are equal up to $o(1)$, because $\log c=\frac12\log2+\frac14$ and $1-(k-1)^2=2k-k^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:host} for even $N$]
Let $N$ be large and $G\in\Hcl_N(c_0,\delta)$, of degree $g$. Note that $1\le\beta\le2N^{\delta/10^6}$ and $2\beta<g$.

\emph{Case $d\le\beta$.} This is Proposition~\ref{in:host}(i) with Lemma~\ref{lem:stirling}.

\emph{Case $d\ge g-\beta$.} Taking complements in $G$, we get $Z_d(G)=Z_{g-d}(G)$. If $d\le g-1$, then $1\le g-d\le\beta$, and the previous case applies.

\emph{Case $\beta<d<g-\beta$.} Lemma~\ref{lem:hostid} gives
\[
 Z_d(G)=Z_\beta(G)\prod_{l=\beta+1}^{d}\frac{\zeta^*_{g-l+1}(G)}{\zeta^*_l(G)} .
\]
All the indices $l$ and $g-l+1$ lie in $[\beta,g]$. In the numerator, as in the denominator, each index occurs at most once. By Proposition~\ref{in:host}(ii), replacing every $\zeta^*_i(G)$ by $\lambda(G)\,\zeta_i$ changes the product by a factor $1+o(1)$. The numerator and the denominator have the same number $d-\beta$ of factors, so the powers of $\lambda(G)$ cancel, and
\[
 Z_d(G)=(1+o(1))\,Z_\beta(G)\prod_{l=\beta+1}^{d}\frac{\zeta_{g-l+1}}{\zeta_l}=(1+o(1))\,Z_\beta(G)\,\frac{Q_{g-\beta}}{Q_{g-d}}\cdot\frac{Q_\beta}{Q_d} .
\]
We insert the values of Lemma~\ref{lem:Q}. The exponents of $c$ add up to $(g-\beta-1)+(\beta-1)-(g-d-1)-(d-1)=0$, and the exponentials cancel in the same way. By the first case, $Z_\beta(G)=(1+o(1))\,B(g,\beta)$. Hence
\[
 Z_d(G)=(1+o(1))\,\frac{c\,W(g)}{W(\beta)\,W(g-\beta)}\cdot\frac{W(g-\beta)\,W(\beta)}{W(g-d)\,W(d)}=(1+o(1))\,B(g,d) .
\]
All the estimates are uniform in $G$ and $d$.
\end{proof}

For $d=1$ the theorem gives the number of perfect matchings of $G$ up to a factor $1+o(1)$ only. The number of one-factorizations of $G$ involves products of about $g$ such numbers, and it depends on $G$ in a finer way: see Proposition~\ref{in:dense}.

\section{Factors of dense graphs: proof of Theorem \ref{thm:host} for odd \texorpdfstring{$N$}{N}}\label{sec:oddhosts}

In this section $N$ is odd, so that $D=N-1$ and all the degrees are even; \emph{sums and products over degrees run over even integers only}. The constants $c_0$ and $0<\delta<\frac1{10}$ are fixed. We may assume $c_0<1$, since otherwise $\Hcl_N(c_0,\delta)$ is empty. We write $G$ for a graph in $\Hcl_N(c_0,\delta)$, $g$ for its degree and $A_*$ for its adjacency matrix. As before, $\mathcal S_j(G)$ is the set of the $j$-factors of $G$, and $Z_j(G)=|\mathcal S_j(G)|$. Let $\nu_j$ be the uniform law on $\mathcal S_j(G)$; for $G=K_N$ this is $\mu_j$. From now on
\[
 \zeta_j=\E_jZ_2,\qquad \zeta^*_j(G)=\E_{\nu_j}Z_2
\]
are mean numbers of $2$-factors, and no longer of perfect matchings. The constants $C$ may change from line to line. They and the terms $o(1)$ depend only on $c_0$ and $\delta$ (and $o(1)$ on $N$), never on $G$, $j$ or $d$. We always suppose that $N$ is large in terms of $c_0$ and $\delta$.

\subsection{The plan}
Put $\kappa=\delta/10^7$, and let $\beta$ be the least even integer with $\beta\ge N^\kappa$. By Lemma~\ref{lem:hostid} with $a=2$,
\begin{equation}\label{eq:oddid}
 Z_l(G)\,\zeta^*_l(G)=Z_{l-2}(G)\,\zeta^*_{g-l+2}(G)\qquad(l\text{ even},\ 2\le l\le g),
\end{equation}
provided that the sets of factors are not empty, which is Proposition~\ref{in:oddhost}(ii) below. The proof of Theorem~\ref{thm:host} will be that of Section~\ref{sec:hosts}, once the following substitute for Proposition~\ref{in:host}(ii) is known.

\begin{proposition}\label{prop:oddmean}
There are numbers $\hat\zeta_j>0$, $\beta\le j\le D$, depending only on $\delta$, $N$ and $j$, and numbers $\lambda(G)>0$ for $G\in\Hcl_N(c_0,\delta)$, with $\lambda(K_N)=1$ and $\lambda(G)=1+O(N^{-\delta})$, such that, uniformly over $G$,
\[
 \sum_{\beta\le j\le g}\Bigl|\frac{\zeta^*_j(G)}{\lambda(G)\,\hat\zeta_j}-1\Bigr|=o(1).
\]
\end{proposition}

The essential point is again that $\lambda(G)$ does not depend on $j$. Sections~\ref{ss:oddimports} to~\ref{ss:oddexc} prove the proposition, and Section~\ref{ss:oddend} the theorem.

\subsection{What is used from the article on dense graphs}\label{ss:oddimports}
For a graph $F$ let $v(F)$, $e(F)$ and $\iota(F)$ be the numbers of its vertices, of its edges and of its pairs of adjacent edges, and let $\inj(F,H)$ be the number of injective maps from the vertices of $F$ to those of $H$ that send edges to edges. We fix, in this order,
\[
 \ell=\Bigl\lceil\frac2\kappa\Bigr\rceil+2,\qquad \rho=\frac\delta{4\ell},\qquad k_1=\Bigl\lceil\frac1\kappa\Bigr\rceil+1,\qquad k_0=\Bigl\lceil\frac{8k_1}\rho\Bigr\rceil,\qquad \tau=\frac{\rho^2}{4\cdot10^5k_1},
\]
and an integer $L_0\ge1$ with $\tau(L_0+1)\ge10k_1$.
Let $\mathcal C$ be the finite family, up to isomorphism, of the connected simple graphs that contain at least one cycle and have at most $\max(L_0,2\ell)$ edges. For $F\in\mathcal C$ we have $v(F)\le e(F)$. For $H\in\mathcal S_j(G)$ and real $y$ put
\begin{equation}\label{eq:oddT}
 T_F(H)=\frac{\inj(F,H)}{j^{e(F)}},\quad t^*_F(y)=\frac{\inj(F,G)}{g^{e(F)}}\Bigl(1-\iota(F)\Bigl(y-\frac1g\Bigr)\Bigr),\quad \Dev(H)=\sum_{F\in\mathcal C}\bigl|T_F(H)-t^*_F(1/j)\bigr| .
\end{equation}

\begin{proposition}[from {\DHo{Sections~5 and~7--9}}]\label{in:oddhost}
Let $N\to\infty$ through the odd integers. All degrees are even.
\begin{enumerate}
\item[(i)] Uniformly over $G\in\Hcl_N(c_0,\delta)$, with $g=pN$, and $2\le k\le2N^{\delta/10^6}$,
\[
 Z_k(G)=\frac{(Nk-1)!!}{k!^{\,N}}\;p^{Nk/2}\exp\Bigl(\frac14+\frac1{4p}-\frac{(k-1)^2}{4p}+o(1)\Bigr)=(1+o(1))\,B(g,k).
\]
\item[(ii)] $\mathcal S_j(G)\neq\varnothing$ for $0\le j\le g$.
\item[(iii)] There are $\omega\in(0,1)$ and $C$ such that $\E_{\nu_j}\exp\bigl(j^{1+\omega}\Dev\bigr)\le C$ for $C\le j\le g$.
\item[(iv)] Let $m\ge1$ be fixed, let $2\le k\le g/2$, and let $A$ be uniform in $\mathcal S_k(G)$. Then $\PP(E\subset A)\le(Ck/N)^{|E|}$ for every set $E$ of at most $m$ edges of $G$, where $C$ depends also on $m$.
\item[(v)] If $N^\kappa/2\le j\le g$, $H\in\mathcal S_j(G)$ and $\Dev(H)\le1/j$, then $\norm{A_H/j-\Pi}\le j^{-\rho}$, where $A_H$ is the adjacency matrix of $H$.
\end{enumerate}
\end{proposition}
\begin{proof}
In \cite{DH} these statements are Proposition~5.1 (for $N_k$), Lemma~7.3, Proposition~8.1, Lemma~7.4 and Lemma~9.1, and $N$ is even throughout. We indicate what the proofs use of the parity of $N$.

(i) The proof of \DHo{Proposition~5.1} represents $Z_k(G)$ by a Gaussian integral, in one real variable $x$ for the case of $k$-factors (case~U there, with the polynomial $x^k$), and then computes the probability that a random pairing of $Nk$ half-edges has no double edge. The pairings exist, and the formulas have a meaning, as soon as $Nk$ is even. The parity of $N$ itself is used once, in step~(v) of the proof of \DHo{Proposition~5.2}: changing the sign of $x$ multiplies a product of $N$ factors, each homogeneous of degree $k$, by $(-1)^{Nk}$. This is $1$ when $Nk$ is even. The rest of the proof does not change. The second equality is Lemma~\ref{lem:stirling}.

(ii) Since $g$ and $j$ are even, this is the first case in the proof of \DHo{Lemma~7.3}. One orients $G$ along Eulerian circuits, which gives a $g/2$-regular bipartite graph between two copies of $[N]$. By \DHo{Lemma~7.2} this graph has a $j/2$-factor, and a $j/2$-factor of it gives a $j$-factor of $G$. Perfect matchings of $G$ occur only in the other cases of that proof. The same case gives the lower bound $\e^{-CN\log N}$ of the lemma for the probability that a random subgraph of $G$ with edge density $j/g$ is $j$-regular.

(iii), (iv) The proofs of \DHo{Lemma~7.4 and Proposition~8.1} exchange edges and non-edges of a factor along closed alternating walks in $G$. They use the norm condition \eqref{eq:host} and the lower bound in \DHo{Lemma~7.3} just mentioned, but neither perfect matchings nor the parity of $N$. We take the constant $K$ of \DHo{Proposition~8.1} equal to $1$.

(v) The proof of \DHo{Lemma~9.1} estimates the trace of $(A_H/j)^{2\ell}$ by numbers of copies of quotients of the cycle of length $2\ell$; those that contain a cycle belong to $\mathcal C$. Parity plays no role. The lower bound on $j$ is used only for the quotients that are trees, for which one needs $j^{\ell-1}\ge N$. This holds for $j\ge N^\kappa/2$, because $(\ell-1)\kappa\ge2+\kappa$.
\end{proof}

The following consequence of~(iii) is used several times: for $N^\kappa/2\le j\le g$,
\begin{equation}\label{eq:oddtail}
 \E_{\nu_j}\Dev\le C\,j^{-1-\omega},\qquad \nu_j\bigl(\Dev>1/j\bigr)\le C\e^{-j^{\omega}} .
\end{equation}

\subsection{The number of \texorpdfstring{$2$}{2}-factors of one graph}\label{ss:oddlocal}
Let $H$ be a $j$-regular graph on $[N]$. In \cite{BD} the number $Z_2(H)$ is written as an integral over a real variable $x$, whose main part involves a function $\Sp_H(x)$, the \emph{local polynomial} \cite[(8.2)]{BD}, taken here with $a=2$ and for the truncation order $L_0$ fixed above. It is analytic for complex $|x|<2x_0$ and real for real $x$, where $x_0>0$ is an absolute constant. Its description is recalled in the proof of Lemma~\ref{lem:oddshape}. For $0<c_*\le x_0$ put
\[
 I_H=\sqrt{\frac N{2\pi}}\int_{-c_*}^{c_*}\exp\Bigl(-\frac{Nx^2}2+\Sp_H(x)\Bigr)\dif x .
\]

\begin{proposition}[from {\BD{Sections~6--9}}]\label{prop:oddlocal}
One can choose $c_*\le\frac12$, depending only on $\delta$, such that the following holds for $N$ large, $N^\kappa\le j\le D$ and every $j$-regular graph $H$ on $[N]$.
\begin{enumerate}
\item[(i)] $|\Sp_H(0)|+|\Sp_H'(0)|\le CN/j$, $\ -2N\le\Sp_H''(x)\le0$ for real $|x|\le c_*$, $\ |\Sp_H(x)|\le CN$ for complex $|x|<2x_0$, and $I_H\ge\e^{-CN/j}/C$.
\item[(ii)] If $\norm{A_H/j-\Pi}\le j^{-\rho/2}$, then $\displaystyle Z_2(H)=\frac2c\,B(j,2)\,I_H\,\bigl(1+O(N^{-4})\bigr)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) is contained in \BD{Lemma~8.16} and in the steps~(i) and~(iv) of the proof of \BD{Proposition~8.17}, where $c_*$ is denoted by $c_0$. These statements hold for every $j$-regular graph, without any condition on its norm, and their proofs need only that $j$ is larger than a constant. The choice of $c_*$ depends on a bound for the third derivative of $\Sp_H$, hence on the number of terms in $\Sp_H$; so $c_*$ is chosen \emph{after} $L_0$, and depends on $\delta$.

(ii) is the second case of \BD{Proposition~9.1}, in which no vertex has been removed ($S=\varnothing$ there). It is stated in \cite{BD} for $j\ge b$ and for an exponent of the norm which does not depend on $\delta$; here the exponent is $\rho/2$, and $j$ may be as small as $N^\kappa$. We have gone through the proof with the constants $k_0$, $\tau$ and $L_0$ fixed above and with $\rho/2$ in the place of the exponent called $\rho$ there. For $S=\varnothing$, neither the cleaning procedure nor the pattern counts nor the estimates at the boundary of a removed set are used. The lower bound on $j$ enters in the following places. We use $N\le j^{k_1}$.
\begin{itemize}
\item \emph{The covariance matrix $\Sigma$} \BD{Lemma~7.2}. Its Neumann series is cut after $k_0$ terms. By the choice of the constants, $(\frac\rho2-\tau)k_0\ge3k_1$ and $\tau k_0\le\frac\rho2\cdot10^{-4}$. So the norm of the tail is at most $j^{-3k_1}\le N^{-3}$, its absolute row sums are at most $N^{-2}$, and those of the other terms are at most $Cj^{\tau k_0}$. This gives \cite[(7.6)]{BD}. Part~(c) of the lemma is not needed: the means and the variances of the local measures do not depend on the vertex, and $(A_H/j-\Pi)\mathbf1=0$, so $\Sigma\mathbf1=0$.
\item \emph{The zero-free disc} \BD{Lemma~7.12 and Theorem~7.3}. The conditions bear on $j$ only, and they hold for $j$ larger than a constant: with the parameter $\tilde u=3j^{-\rho/6}$ of that lemma they follow from $\tau<\rho/6$, $10\tau+\rho<1$ and $\tau k_0<\rho/6$.
\item \emph{The truncation at order $L_0$} \BD{Lemma~8.1}. The error is at most $4CNj^{-\tau(L_0+1)}\le4CN\cdot N^{-10}$, and $O(N^{-5})$ suffices.
\item \emph{The remaining part of the integral in $x$} \BD{Lemma~9.4, Propositions~9.5 and~9.6}. Factors $\e^{CN/j+CNj^{-\rho/4}}$ are compared with $\e^{-\kappa_0N}$, where $\kappa_0>0$ is a constant. It suffices that $j$ is larger than a constant.
\end{itemize}
The symmetry $z\mapsto-z$ in \BD{Proposition~9.6}, which produces the factor $2$, requires that the sum of the prescribed degrees be even. This sum is $2N$.
\end{proof}

We now describe how $\Sp_H$ depends on $H$.

\begin{lemma}\label{lem:oddshape}
There are an absolute constant $y_1>0$ and a function $\mathcal Q_N(x,y,h)$ of complex $x$ with $|x|<2x_0$, of $y\in[0,y_1]$ and of $h\in\R^{\mathcal C}$ with the following properties. It is a polynomial in $h$ of bounded degree, whose coefficients are analytic in $x$, real for real $x$, and bounded together with their derivatives in $y$, uniformly in $N$. For every $j\ge1/y_1$ and every $j$-regular graph $H$ on $[N]$,
\[
 \Sp_H(x)=N\,\mathcal Q_N\bigl(x,\tfrac1j,h(H)\bigr),\qquad h_F(H)=\frac{\inj(F,H)}{N\,j^{e(F)}}=\frac{T_F(H)}N\in[0,1]\quad(F\in\mathcal C).
\]
\end{lemma}
\begin{proof}
\emph{The local measure.} Put $y=1/j$. In \BD{Section~6.2}, for $a=2$, one has $p=2y$, $q=1-2y$, and
\[
 \Lm[f]=\frac1{2\pi\mathrm i\,\theta_0}\oint_{|z|=1}(q+pz)^j\,f(\xi(z))\,\frac{\dif z}{z^3},\qquad \xi(z)=\sqrt{2(1-2y)}\;\frac{z-1}{1+2y(z-1)},
\]
where $\theta_0$ is such that $\Lm[1]=1$; moreover $\psi(x)=\Lm[\e^{x\xi}]$, and $m_r(x)=\Lm[\xi^r\e^{x\xi}]/\psi(x)$. On the circle, $(q+pz)^j=\exp\bigl(y^{-1}\log(1+2y(z-1))\bigr)$ is analytic in $y$ near $0$, with the value $\e^{2(z-1)}$ at $y=0$. So $\theta_0$, the coefficient of $z^2$ in $(q+pz)^j$, is analytic in $y$ near $0$, with the value $2\e^{-2}\ne0$ at $y=0$. Hence, after decreasing $x_0$ and for a suitable $y_1$, $\log\psi(x)$ and the moments $m_r(x)$ are analytic functions of $(x,y)$ for $|x|<2x_0$ and $|y|<2y_1$; each of them is bounded, and so are their derivatives in $y$ for $0\le y\le y_1$. They are real for real $x$ and $y$.

\emph{The sum over patterns.} By \BD{Lemma~8.2(b)}, $\Sp_H(x)$ is the sum of $N\log\psi(x)$ and of finitely many terms
\begin{equation}\label{eq:oddterm}
 \gamma_\Phi(x)\;j^{-m}N^{-l}\inj(\bar\Phi,H),
\end{equation}
where $\Phi$ runs over the connected patterns with $m$ adjacency links and $l$ constant links, $1\le m+l\le L_0$; $\gamma_\Phi$ is a polynomial in the moments $m_r(x)$ with rational coefficients; and $\bar\Phi$ is the simple graph formed by the vertices of $\Phi$ and the pairs joined by an adjacency link. Let $u\le m$ be the number of edges of $\bar\Phi$ and $\chi$ the number of its components. As $\Phi$ is connected, $\chi\le l+1$. By the first part of \DHo{Lemma~4.2}, whose proof does not use the parity of $N$,
\[
 \inj(\bar\Phi,H)=N^\chi j^u\,Q_{\bar\Phi}\bigl(\tfrac1N,\tfrac1j,h(H)\bigr),
\]
where $Q_{\bar\Phi}$ is a polynomial that depends only on $\bar\Phi$ and involves only connected graphs with a cycle and at most $u\le L_0$ edges. So \eqref{eq:oddterm} is $N$ times $\gamma_\Phi(x)\,N^{\chi-l-1}y^{m-u}\,Q_{\bar\Phi}(\frac1N,y,h)$, where $\chi-l-1\le0$ and $m-u\ge0$. This gives $\mathcal Q_N$. Finally $\inj(F,H)\le Nj^{v(F)-1}\le Nj^{e(F)}$ for connected $F$, so $h_F(H)\in[0,1]$.
\end{proof}

For real $h$ with $\max_F|h_F|\le2$ and $j\ge1/y_1$ put
\[
 J_j(h)=\sqrt{\frac N{2\pi}}\int_{-c_*}^{c_*}\exp\Bigl(N\Bigl(-\frac{x^2}2+\mathcal Q_N\bigl(x,\tfrac1j,h\bigr)\Bigr)\Bigr)\dif x>0,\qquad\text{so that}\quad I_H=J_j(h(H)).
\]
Since $\mathcal Q_N$ is Lipschitz in $h$, uniformly in the other variables,
\begin{equation}\label{eq:oddlip}
 |\log J_j(h)-\log J_j(h')|\le CN\sum_{F\in\mathcal C}|h_F-h'_F| .
\end{equation}

\subsection{The host changes the number of \texorpdfstring{$2$}{2}-factors by a constant factor}
Let $t^K_F$ be the function $t^*_F$ of \eqref{eq:oddT} for $K_N$ in place of $G$, that is, with $(N)_{v(F)}=N(N-1)\cdots(N-v(F)+1)$ and $D$ in place of $\inj(F,G)$ and $g$. Note that $K_N\in\Hcl_N(c_0,\delta)$ for $N$ large. Put $h^*(y)=t^*(y)/N$ and $h^K(y)=t^K(y)/N$.

\begin{lemma}\label{lem:oddconstant}
There is $\lambda(G)=1+O(N^{-\delta})$, with $\lambda(K_N)=1$, such that for $\beta\le j\le g$
\[
 \log J_j\bigl(h^*(\tfrac1j)\bigr)-\log J_j\bigl(h^K(\tfrac1j)\bigr)=\log\lambda(G)+O\bigl(N^{-\delta}/j\bigr).
\]
\end{lemma}
\begin{proof}
\emph{Copies in the host.} Let $F\in\mathcal C$, $v=v(F)$, $e=e(F)$. Write $\inj(F,G)$ as a sum over all maps, up to $O(N^{v-1})$, and replace the $e$ factors $A_*$ by $\frac gN\mathbf J$ one at a time. Each replacement costs at most $N^{v-2}\cdot N\,\norm{A_*-\frac gN\mathbf J}\le N^{v-\delta}$, because, when all the vertices but the two ends of the edge in question are fixed, one has a bilinear form in the matrix $A_*-\frac gN\mathbf J$ with coefficients in $[0,1]$. Hence $\inj(F,G)=N^v(g/N)^e+O(N^{v-\delta})$. As $v\le e$ and $g\ge c_0N$,
\[
 \Bigl|\frac{\inj(F,G)}{g^e}-\frac{(N)_v}{D^e}\Bigr|\le CN^{-\delta} .
\]
The functions $t^*_F$ and $t^K_F$ are affine in $y$, and $\frac1g,\frac1D=O(\frac1N)$. So for $0\le y\le y_1$ the functions $t^*$, $t^K$ and their derivatives are bounded, and $t^*-t^K$ and its derivative are $O(N^{-\delta})$.

\emph{The difference of the exponents.} Put
\[
 \Theta(x,y)=N\bigl[\mathcal Q_N(x,y,h^*(y))-\mathcal Q_N(x,y,h^K(y))\bigr].
\]
Since $h^*$, $h^K$ and their derivatives are $O(1/N)$, and $h^*-h^K$ and its derivative are $O(N^{-1-\delta})$, Lemma~\ref{lem:oddshape} gives $|\Theta|+|\partial_y\Theta|\le CN^{-\delta}$ for $|x|<2x_0$ and $0\le y\le y_1$. By Cauchy's inequalities, $|\partial_x\Theta|+|\partial_x^2\Theta|\le CN^{-\delta}$ for $|x|\le x_0$. We put $\lambda(G)=\e^{\Theta(0,0)}$. For $G=K_N$ we have $\Theta=0$ and $\lambda(K_N)=1$.

\emph{A probability measure.} Fix $j$ and let $\varphi(x)=N(-\frac{x^2}2+\mathcal Q_N(x,\frac1j,h^K(\frac1j)))$. Let $\pi_j$ be the probability measure on $[-c_*,c_*]$ with density proportional to $\e^\varphi$. We show that
\begin{equation}\label{eq:oddcentre}
 \int x\,\dif\pi_j=O\Bigl(\frac1j\Bigr),\qquad\int x^2\,\dif\pi_j=O\Bigl(\frac1N+\frac1{j^2}\Bigr).
\end{equation}
By \eqref{eq:oddtail} for the host $K_N$, there is a $j$-regular graph $H_0$ with $\sum_F|T_F(H_0)-t^K_F(\frac1j)|\le1$. By Lemma~\ref{lem:oddshape}, $\varphi(x)$ differs from $-\frac{Nx^2}2+\Sp_{H_0}(x)$ by $O(1)$ for $|x|<2x_0$, and the same holds for the first two derivatives for $|x|\le x_0$. So Proposition~\ref{prop:oddlocal}(i) gives, for $N$ large and real $|x|\le c_*$,
\[
 |\varphi'(0)|\le\frac{CN}j,\qquad-4N\le\varphi''(x)\le-\frac N2,\qquad|\varphi'''(x)|\le CN .
\]
In particular $\varphi(\pm c_*)\le\varphi(0)+CN/j-c_*^2N/4\le\varphi(0)-c_*^2N/8$. On the interval of length $N^{-1/2}$ that has $0$ as an end and on which $\varphi'(0)x\ge0$, we have $\varphi\ge\varphi(0)-2$. Hence $\e^{\varphi(\pm c_*)}\le\frac1N\int\e^\varphi$ for $N$ large. Integrating $(\e^\varphi)'$ and $(x\e^\varphi)'$ over $[-c_*,c_*]$ we get
\[
 \Bigl|\int\varphi'\,\dif\pi_j\Bigr|\le\frac1N,\qquad\Bigl|1+\int x\varphi'\,\dif\pi_j\Bigr|\le\frac1N .
\]
Let $s^2=\int x^2\dif\pi_j$, $s\ge0$. Since $x\varphi'(x)\le\varphi'(0)x-\frac N2x^2$, the second relation gives $\frac N2s^2\le2+\frac{CN}js$, hence $s^2\le C(\frac1N+\frac1{j^2})$. By Taylor's formula $\varphi'(x)=\varphi'(0)+\varphi''(0)x+O(Nx^2)$, and the first relation gives
\[
 \frac N2\Bigl|\int x\,\dif\pi_j\Bigr|\le\frac1N+\frac{CN}j+CNs^2\le\frac{C'N}j .
\]
This proves \eqref{eq:oddcentre}.

\emph{Conclusion.} For $y=\frac1j$ and real $|x|\le c_*$, the bounds on $\Theta$ give $\e^{\Theta(x,y)}=\e^{\Theta(0,y)}\bigl(1+x\,\partial_x\Theta(0,y)+O(N^{-\delta}x^2)\bigr)$. By \eqref{eq:oddcentre},
\[
 \frac{J_j(h^*(y))}{J_j(h^K(y))}=\int\e^{\Theta(x,y)}\,\dif\pi_j(x)=\e^{\Theta(0,y)}\bigl(1+O(N^{-\delta}/j)\bigr).
\]
Finally $|\Theta(0,\frac1j)-\Theta(0,0)|\le CN^{-\delta}/j$.
\end{proof}

It is important here that the mean of $x$ is $O(1/j)$, while its standard deviation is of order $N^{-1/2}$ for large $j$: an error $N^{-1/2-\delta}$ for each degree could not be summed up to $j\sim N$.

Put
\begin{equation}\label{eq:oddzhat}
 \hat\zeta_j=\frac2c\,B(j,2)\,J_j\bigl(h^K(\tfrac1j)\bigr)\qquad(\beta\le j\le D),
\end{equation}
which depends only on $\delta$, $N$ and $j$. Let $\beta\le j\le g$ and $H\in\mathcal S_j(G)$ with $\norm{A_H/j-\Pi}\le j^{-\rho/2}$. As $N\sum_F|h_F(H)-h^*_F(\frac1j)|=\Dev(H)$, Proposition~\ref{prop:oddlocal}(ii), \eqref{eq:oddlip} and Lemma~\ref{lem:oddconstant} give
\begin{equation}\label{eq:oddZ2}
 \Bigl|\log\frac{Z_2(H)}{\lambda(G)\,\hat\zeta_j}\Bigr|\le C\Bigl(\Dev(H)+\frac{N^{-\delta}}j+N^{-4}\Bigr).
\end{equation}

\subsection{The exceptional factors}\label{ss:oddexc}
For the other graphs $H$ we need an upper bound.

\begin{lemma}\label{lem:oddupper}
Let $c_1>0$ be fixed. For every $j$-regular graph $H$ on $[N]$ with $j\ge c_1N$, $Z_2(H)\le N^CB(j,2)$, where $C$ depends on $c_1$.
\end{lemma}
\begin{proof}
Orient every cycle of a $2$-factor of $H$. Since the cycles have length at least $3$, this gives a permutation $\sigma$ of $[N]$ such that $v\sigma(v)$ is an edge of $H$ for every $v$, and $\sigma$ determines the $2$-factor. So $Z_2(H)$ is at most the permanent of $A_H$, which is at most $(j!)^{N/j}$ by Br\'egman's inequality (proved in this form, for every $N$, inside the proof of \DHo{Lemma~10.1}). From $j!\le\e\,j\,(j/\e)^j$ we get $(j!)^{N/j}\le(j/\e)^N(\e N)^{1/c_1}$. On the other hand $W(2)=1$, so
\[
 B(j,2)=c\,\frac{W(j)}{W(j-2)}=c\,(j-1)^N\Bigl(1-\frac2j\Bigr)^{(j-2)N/2}=\Bigl(\frac j\e\Bigr)^N\e^{O(N/j)} .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:oddmean}]
Let $\beta\le j\le g$ and $\eta_j=j^{-1-\omega}+N^{-\delta}/j+N^{-4}$. For a random variable $X$ and an event $\mathcal A$ we write $\E[X\,;\,\mathcal A]$ for the mean of $X\mathbf1_{\mathcal A}$. We call $H\in\mathcal S_j(G)$ \emph{exceptional} if $\norm{A_H/j-\Pi}>3j^{-\rho}$ or $\Dev(H)>1$. By Proposition~\ref{in:oddhost}(v) and \eqref{eq:oddtail}, this has probability at most $C\e^{-j^\omega}$ under $\nu_j$. If $H$ is not exceptional, then $3j^{-\rho}\le j^{-\rho/2}$ and the right side of \eqref{eq:oddZ2} is bounded, so $|Z_2(H)/(\lambda(G)\hat\zeta_j)-1|\le C(\Dev(H)+N^{-\delta}/j+N^{-4})$. With \eqref{eq:oddtail},
\begin{equation}\label{eq:oddne}
 \E_{\nu_j}\bigl[Z_2\,;\,H\text{ not exceptional}\bigr]=\lambda(G)\,\hat\zeta_j\,\bigl(1+O(\eta_j)\bigr).
\end{equation}
Let $\mathsf n_j$ be the quotient of $\E_{\nu_j}[Z_2\,;\,H\text{ exceptional}]$ by $\zeta^*_j(G)$, which is positive. The left side of \eqref{eq:oddne} is $(1-\mathsf n_j)\,\zeta^*_j(G)$. So, as soon as $\mathsf n_j\le\frac12$,
\[
 \Bigl|\frac{\zeta^*_j(G)}{\lambda(G)\,\hat\zeta_j}-1\Bigr|\le C(\eta_j+\mathsf n_j).
\]
We have $\sum_{j\ge\beta}\eta_j\le C(\beta^{-\omega}+N^{-\delta}\log N+N^{-3})=o(1)$. It remains to bound $\mathsf n_j$.

\emph{Degrees $j>g/2$.} Here $N/j\le2/c_0$. Let $H_0$ be the graph of the proof of Lemma~\ref{lem:oddconstant}. Proposition~\ref{prop:oddlocal}(i) and \eqref{eq:oddlip} give $J_j(h^K(\frac1j))\ge I_{H_0}/C\ge1/C'$. By \eqref{eq:oddne}, $\zeta^*_j(G)\ge B(j,2)/C$. Lemma~\ref{lem:oddupper} gives $\mathsf n_j\le N^C\e^{-j^\omega}$.

\emph{Degrees $\beta\le j\le g/2$.} The map $(H,F)\mapsto(H\setminus F,F)$ is a bijection from the pairs formed by $H\in\mathcal S_j(G)$ and a $2$-factor $F$ of $H$ to the pairs formed by $H'\in\mathcal S_{j-2}(G)$ and a $2$-factor $F$ of $G\setminus H'$. Therefore
\[
 \mathsf n_j=\frac{\E_{\nu_{j-2}}\bigl[Z_2(G\setminus H')\,r(H')\bigr]}{\E_{\nu_{j-2}}\bigl[Z_2(G\setminus H')\bigr]},
\]
where $r(H')$ is the proportion of the $2$-factors $F$ of $G\setminus H'$ for which $H'\cup F$ is exceptional. Let $g'=g-j+2\ge g/2$ be the degree of $G\setminus H'$. We call $H'$ \emph{good} if $\norm{A_{H'}/(j-2)-\Pi}\le(j-2)^{-\rho}$. As $j-2\ge N^\kappa/2$, the probability that $H'$ is not good is at most $C\e^{-(j-2)^\omega}$.

If $H'$ is good, then
\[
 \frac{A_{G\setminus H'}}{g'}-\Pi=\frac g{g'}\Bigl(\frac{A_*}g-\Pi\Bigr)-\frac{j-2}{g'}\Bigl(\frac{A_{H'}}{j-2}-\Pi\Bigr)
\]
has norm at most $2N^{-\delta}+(j-2)^{1-\rho}/g'\le CN^{-\rho}$, and $G\setminus H'\in\Hcl_N(\frac{c_0}2,\frac\rho2)$. So Proposition~\ref{in:oddhost}(i) for this class and $k=2$ shows that $Z_2(G\setminus H')=(1+o(1))\,B(g',2)$. For every $H'$, $Z_2(G\setminus H')\le N^CB(g',2)$ by Lemma~\ref{lem:oddupper}. Hence
\[
 \mathsf n_j\le2\,\E_{\nu_{j-2}}\bigl[r(H')\,;\,H'\text{ good}\bigr]+N^C\e^{-(j-2)^\omega}.
\]

Let $H'$ be good, and let $H=H'\cup F$. Since $A_H=A_{H'}+A_F$, we have $\norm{A_H/j-\Pi}\le(j-2)^{-\rho}+\frac4j\le3j^{-\rho}$. So $H$ can be exceptional only if $\Dev(H)>1$. For $M\in\mathcal C$ let $\mathrm{new}_M$ be the number of injections counted in $\inj(M,H)$ that use an edge of $F$. Then $T_M(H)=(1-\frac2j)^{e(M)}T_M(H')+\mathrm{new}_M/j^{e(M)}$. As $t^*_M$ is affine with bounded coefficients,
\[
 \Dev(H)\le\Dev(H')+\frac Cj+\sum_{M\in\mathcal C}\frac{\mathrm{new}_M}{j^{e(M)}} .
\]
If $\Dev(H)>1$, then $\Dev(H')>\frac14$, which has probability at most $C\e^{-(j-2)^\omega}$, or $\mathrm{new}_M\ge j^{e(M)}/C$ for some $M\in\mathcal C$.

\emph{The second moment of $\mathrm{new}_M$.} Let $H'$ have the law $\nu_{j-2}$ and, given $H'$, let $F$ be a uniform $2$-factor of $G\setminus H'$. We claim that
\begin{equation}\label{eq:oddnew}
 \E\bigl[\mathrm{new}_M^2\,;\,H'\text{ good}\bigr]\le C\,j^{2e(M)-2}.
\end{equation}
Expand $\mathrm{new}_M^2$ into pairs of injections of $M$, each using an edge of $F$. Let $\mathsf U$ be the union of the two images, $S_F$ the set of the edges of $\mathsf U$ that lie in $F$, and $S_o$ the set of the others, which lie in $H'$. By Proposition~\ref{in:oddhost}(iv) for the host $G\setminus H'$ and $k=2$, $\PP(S_F\subset F\mid H')\le(C/N)^{|S_F|}$ when $H'$ is good; by the same statement for $G$, $\PP(S_o\subset H')\le(Cj/N)^{|S_o|}$. Every component of $\mathsf U$ is connected and contains a cycle, so $\mathsf U$ has at most $|S_F|+|S_o|$ vertices, and for each of the boundedly many types of pairs with a given partition of the edges into $S_F$ and $S_o$ there are at most $N^{|S_F|+|S_o|}$ pairs. Finally $|S_o|\le2(e(M)-1)$, because each of the two copies of $M$ has an edge in $F$. So each type contributes at most $Cj^{|S_o|}\le Cj^{2e(M)-2}$. This proves \eqref{eq:oddnew}.

By Markov's inequality, $\E_{\nu_{j-2}}[r(H')\,;\,H'\text{ good}]\le Cj^{-2}+C\e^{-(j-2)^\omega}$. Altogether $\mathsf n_j\le Cj^{-2}+N^C\e^{-(j-2)^\omega}$ for $\beta\le j\le g/2$. Since $j\ge\beta\ge N^\kappa$, all the $\mathsf n_j$ are at most $\frac12$ for $N$ large, and $\sum_{\beta\le j\le g}\mathsf n_j\le C/\beta+N^{C+1}\e^{-(\beta-2)^\omega}=o(1)$.
\end{proof}

\subsection{End of the proof}\label{ss:oddend}
Proposition~\ref{prop:oddmean} for $G=K_N$ says that $\sum_{\beta\le j\le D}|\zeta_j/\hat\zeta_j-1|=o(1)$. So in that proposition we may replace $\hat\zeta_j$ by $\zeta_j$: uniformly over $G\in\Hcl_N(c_0,\delta)$,
\begin{equation}\label{eq:oddsum}
 \sum_{\beta\le j\le g}\Bigl|\frac{\zeta^*_j(G)}{\lambda(G)\,\zeta_j}-1\Bigr|=o(1).
\end{equation}

\begin{lemma}\label{lem:oddproduct}
Uniformly for even $m$ with $\beta\le m\le D$,
\[
 P(m):=\prod_{\beta<i\le m}\zeta_i=(1+o(1))\;c^{\,(m-\beta)/2}\,\frac{W(m)}{W(\beta)}\,\exp\Bigl(\frac{u(2)\,(m-\beta)}{2N}\Bigr).
\]
\end{lemma}
\begin{proof}
Since $W(2)=1$, we have $B(i,2)=c\,W(i)/W(i-2)$, and $\prod_{m'<i\le m}B(i,2)=c^{(m-m')/2}W(m)/W(m')$. Proposition~\ref{in:local} with $\Delta=a=2$ gives $\zeta_i=B(i,2)\,\e^{u(2)/N}(1+O(i^{-1-\omega'}))$ for $i\ge b$, where $\omega'>0$ is the constant of that proposition. Let $b'$ be the least even integer with $b'\ge b$; then $\beta<b'$. Since $\sum_{i\ge b}i^{-1-\omega'}=o(1)$, we obtain the product over $b'<i\le m$ when $m>b'$. So it suffices to treat $m\le b'$. In this case the last exponential is $1+o(1)$.

For $G=K_N$, \eqref{eq:oddid} reads $|\Reg_i|\,\zeta_i=|\Reg_{i-2}|\,\zeta_{D-i+2}$. Multiplying over $\beta<i\le m$,
\[
 P(m)=\frac{|\Reg_\beta|}{|\Reg_m|}\prod_{\beta<i\le m}\zeta_{D-i+2} .
\]
The degrees $D-i+2$ are at least $N/2$, so that $\zeta_{D-i+2}=B(D-i+2,2)(1+O(\frac1N))$, and there are at most $b$ of them. Their product is $(1+o(1))\,c^{(m-\beta)/2}\,W(D-\beta)/W(D-m)$. By \eqref{eq:regular}, $|\Reg_\beta|/|\Reg_m|=(1+o(1))\,W(m)W(D-m)/(W(\beta)W(D-\beta))$. The product of these two expressions is the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:host} for odd $N$]
Let $d$ be even, $2\le d\le g-2$. Note that $\beta\le2N^{\delta/10^6}$ and $2\beta<g$. If $d\le\beta$, the claim is Proposition~\ref{in:oddhost}(i). If $d\ge g-\beta$, use $Z_d(G)=Z_{g-d}(G)$ and $B(g,d)=B(g,g-d)$. Let $\beta<d<g-\beta$. By \eqref{eq:oddid},
\[
 Z_d(G)=Z_\beta(G)\prod_{\beta<l\le d}\frac{\zeta^*_{g-l+2}(G)}{\zeta^*_l(G)} .
\]
All the indices lie in $[\beta,g]$, and each of them occurs at most once in the numerator and at most once in the denominator. By \eqref{eq:oddsum} we may replace every $\zeta^*_i(G)$ by $\lambda(G)\,\zeta_i$, at the price of a factor $1+o(1)$. The numerator and the denominator have the same number of factors, so $\lambda(G)$ cancels, and
\[
 Z_d(G)=(1+o(1))\,Z_\beta(G)\,\frac{P(g-\beta)}{P(g-d)\,P(d)} .
\]
Insert the values of Lemma~\ref{lem:oddproduct}. The exponents of $c$ and the exponentials cancel, because $(g-2\beta)-(g-d-\beta)-(d-\beta)=0$. With $Z_\beta(G)=(1+o(1))\,B(g,\beta)$ we get
\[
 Z_d(G)=(1+o(1))\,\frac{c\,W(g)}{W(\beta)\,W(g-\beta)}\cdot\frac{W(g-\beta)\,W(\beta)}{W(g-d)\,W(d)}=(1+o(1))\,B(g,d).
\]
All the estimates are uniform in $G$ and $d$.
\end{proof}

\section{Random regular graphs of large degree}\label{sec:large}

In this section we prove Theorem~\ref{thm:number} when $s$ is at least a constant multiple of $N$.

\begin{lemma}\label{lem:crude}
Let $N\ge3$, let $1\le d<g\le N-1$ with $Ng$ and $Nd$ even, and put
\[
 \Lambda(g,d)=\Bigl(\frac{g^g}{d^d(g-d)^{g-d}}\Bigr)^{N/2}.
\]
For \emph{every} $g$-regular graph $G$ on $[N]$,
\[
 Z_d(G)\le\Lambda(g,d)\le\e^{4N\log N}\,B(g,d).
\]
\end{lemma}
\begin{proof}
Keep each of the $gN/2$ edges of $G$ independently with probability $p=d/g$. A given $d$-factor of $G$ is obtained with probability
\[
 p^{dN/2}(1-p)^{(g-d)N/2}=\Lambda(g,d)^{-1}.
\]
The sum of these probabilities over the $d$-factors of $G$ is at most $1$; this is the first inequality.

For the second one we use $(s/\e)^s\le s!\le\e\,s\,(s/\e)^s$ for $s\ge1$. It gives
\[
 \binom gd\ge\frac{g^g}{d^d(g-d)^{g-d}}\cdot\frac1{\e^2d(g-d)}\ge\frac{\Lambda(g,d)^{2/N}}{\e^2N^2} .
\]
By \eqref{eq:B}, $B(g,d)=c\binom gd^N/\Lambda(g,d)$. Hence $B(g,d)\ge\Lambda(g,d)\,\e^{-2N}N^{-2N}\ge\Lambda(g,d)\,\e^{-4N\log N}$.
\end{proof}

For a $g$-regular graph $G$ on $[N]$ with adjacency matrix $A$ put $V=V_G=A-\frac gD(\mathbf J-I)$. We call $G$ \emph{typical} if
\[
 |x^{\mathsf T}Vy|\le N^{7/4}\qquad\text{for all }x,y\in\{-1,1\}^N ,
\]
and \emph{atypical} otherwise.

\begin{lemma}\label{lem:atypical}
\begin{enumerate}
\item[(i)] For $N$ large and every $1\le g\le D$ with $Ng$ even, the number of atypical $g$-regular graphs on $[N]$ is at most $\e^{-N^{3/2}/2}\,|\Reg_g|$.
\item[(ii)] Fix $c_0>0$. For $N$ large, every typical $g$-regular graph with $g\ge c_0N$ belongs to $\Hcl_N(c_0,\frac1{20})$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) If $g=D$, then $V=0$ and $K_N$ is typical. Let $g<D$ and $p=g/D$. Consider a random graph on $[N]$ in which the pairs are edges independently with probability $p$; let $\xi_{ij}$ be the indicator of the edge $ij$. Define $V$ for this graph by the same formula. For $x,y\in\{-1,1\}^N$,
\[
 x^{\mathsf T}Vy=\sum_{i<j}(\xi_{ij}-p)(x_iy_j+x_jy_i).
\]
This is a sum of $N(N-1)/2$ independent centred variables, each with values in an interval of length at most $2$. By Hoeffding's inequality \cite{Hoeffding},
\[
 \PP\bigl(|x^{\mathsf T}Vy|>N^{7/4}\bigr)\le2\exp\Bigl(-\frac{2\,N^{7/2}}{2N^2}\Bigr)=2\,\e^{-N^{3/2}} .
\]
So the probability that the inequality in the definition of a typical graph fails for some $x,y$ is at most $2\cdot4^N\e^{-N^{3/2}}$. On the other hand, a given $g$-regular graph is obtained with probability $p^{gN/2}(1-p)^{(D-g)N/2}=\Lambda(D,g)^{-1}$. By Lemma~\ref{lem:crude}, the number of atypical $g$-regular graphs is at most
\[
 2\cdot4^N\e^{-N^{3/2}}\Lambda(D,g)\le2\cdot4^N\e^{-N^{3/2}+4N\log N}B(D,g),
\]
and $B(D,g)\le2|\Reg_g|$ for $N$ large, by \eqref{eq:regular}. This proves (i).

(ii) Let $G$ be typical. The form $x^{\mathsf T}Vy$ is linear in $x$ and in $y$, so its maximum over $x,y\in[-1,1]^N$ is attained at vectors of signs. Hence $|x^{\mathsf T}Vy|\le N^{7/4}$ for all $x,y\in[-1,1]^N$. The matrix $V$ is symmetric and its entries are at most $1$ in absolute value. Therefore
\[
 \norm V^4\le\tr V^4=\sum_{j,k}V_{kj}\Bigl(\sum_{i,l}V_{ji}V_{il}V_{lk}\Bigr)\le N^2\cdot N^{7/4},
\]
because, for fixed $j,k$, the inner sum is $x^{\mathsf T}Vy$ with $x_i=V_{ji}$ and $y_l=V_{lk}$. So $\norm V\le N^{15/16}$. Finally $A=V+\frac gD(\mathbf J-I)$ gives
\[
 \frac Ag-\Pi=\frac Vg+\frac{\mathbf J-I}D-\frac{\mathbf J}N=\frac Vg-\frac{I-\Pi}D,\qquad
 \Bigl\lVert\frac Ag-\Pi\Bigr\rVert\le\frac{N^{15/16}}{c_0N}+\frac1D\le N^{-1/20}
\]
for $N$ large, since $\frac1{16}>\frac1{20}$.
\end{proof}

The argument for~(i) is that of \cite[Lemma~5.1]{RF}, where the norm is estimated with a net; the use of sign vectors avoids the net.

\begin{proposition}\label{prop:dense}
Fix $c_0>0$. As $N\to\infty$,
\[
 \E_g\Bigl|\frac{Z_d}{B(g,d)}-1\Bigr|=o(1),
\]
uniformly over all integers $g,d$ with $c_0N\le g\le N-1$, $1\le d<g$ and $Ng$, $Nd$ even.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:host} with $\delta=\frac1{20}$ and Lemma~\ref{lem:atypical}(ii), $|Z_d(G)/B(g,d)-1|\le\eta_N$ for all typical $G\in\Reg_g$, where $\eta_N\to0$ does not depend on $g$, $d$ and $G$. For the atypical ones we use Lemma~\ref{lem:crude}. By Lemma~\ref{lem:atypical}(i), the mean in question is at most
\[
 \eta_N+\e^{-N^{3/2}/2}\bigl(\e^{4N\log N}+1\bigr)=o(1).\qedhere
\]
\end{proof}

\section{Random regular graphs of all degrees, and pairs of disjoint graphs}\label{sec:pairs}

For $d,e\ge1$ with $Nd$, $Ne$ even and $d+e\le D$ let $\mathcal L_{d,e}$ be the set of the pairs $(G_1,G_2)$ of disjoint graphs on $[N]$ such that $G_1$ is $d$-regular and $G_2$ is $e$-regular.

The graphs $G_1$ and $G_2$ will be factorized, into perfect matchings if $N$ is even and into $2$-factors if $N$ is odd. Put $a=1$ if $N$ is even and $a=2$ if $N$ is odd. Every degree $d$ is then a multiple of $a$. Let $\Col_a(G)$ be the number of ordered partitions of a $d$-regular graph $G$ into $d/a$ factors of degree $a$; in the notation of Section~\ref{sec:statements}, $\Col_a=T_\aaa$ for the list $\aaa=(a,\dots,a)$ with sum $d$. Since $W(1)=W(2)=1$, the corresponding number $M_\aaa$ of \eqref{eq:M} is
\begin{equation}\label{eq:Ma}
 M_{d,a}=c^{\,d/a-1}\,W(d)\,\exp\Bigl(\frac{d\,u(a)}{aN}\Bigr).
\end{equation}
For $a=1$ these are $\Col$ and $M_d$. Let $f_d=\Col_a/M_{d,a}$ on $\Reg_d$.

\subsection{Small degrees: the pairs}
\begin{lemma}\label{lem:pairs}
As $N\to\infty$, the following holds uniformly over the integers $d,e\ge1$ with $Nd$, $Ne$ even and $s=d+e<N/4$.
\begin{enumerate}
\item[(i)] $|\mathcal L_{d,e}|=(1+o(1))\,|\Reg_s|\,B(s,d)$.
\item[(ii)] If $(G_1,G_2)$ is uniform in $\mathcal L_{d,e}$, the laws of $G_1$ and of $G_2$ are at total variation distance $o(1)$ from $\mu_d$ and $\mu_e$.
\end{enumerate}
\end{lemma}
\begin{proof}
For a given $G_2\in\Reg_e$, the number of graphs $G_1$ with $(G_1,G_2)\in\mathcal L_{d,e}$ is $Z_d(G_2^{\mathsf c})$. If $G_2\sim\mu_e$, then $G_2^{\mathsf c}\sim\mu_{D-e}$. Here $D-e\ge N/2$ for $N\ge4$, and $d<D-e$. So Proposition~\ref{prop:dense}, with $c_0=\frac12$, applies to the degree $D-e$.

It gives first $\E_{D-e}Z_d=(1+o(1))\,B(D-e,d)$. With \eqref{eq:regular},
\[
 |\mathcal L_{d,e}|=|\Reg_e|\,\E_{D-e}Z_d=(1+o(1))\,B(D,D-e)\,B(D-e,d).
\]
Both $B(D,D-e)\,B(D-e,d)$ and $B(D,s)\,B(s,d)$ are equal to $c^2\,W(D)/(W(D-s)\,W(d)\,W(e))$, and $|\Reg_s|=(1+o(1))\,B(D,s)$ by \eqref{eq:regular}. This proves (i).

Lemma~\ref{lem:renorm}, applied to the map $(G_1,G_2)\mapsto G_2$ with $T(G_2)=Z_d(G_2^{\mathsf c})$ and $M=B(D-e,d)$, gives~(ii) for $G_2$. Exchange $d$ and $e$ for $G_1$.
\end{proof}

\begin{lemma}\label{lem:positive}
Let $x,y\ge0$. Then $(1-xy)^+\le(1-x)^++(1-y)^+$.
\end{lemma}
\begin{proof}
Let $x'=\min(x,1)$ and $y'=\min(y,1)$. Then $1-xy\le1-x'y'=(1-x')+x'(1-y')\le(1-x')+(1-y')$, and the right side is $(1-x)^++(1-y)^+\ge0$.
\end{proof}

\subsection{Proof of Theorem \ref{thm:number}}
Let $0<\eps\le1$ and $\eta=\eps/6$. If $s\ge N/4$, Proposition~\ref{prop:dense} with $c_0=\frac14$ gives the bound $\eps$ for $N$ large, hence for $s\ge K$ if $K$ is large, because $N>s$.

Let now $s<N/4$ and $e=s-d$. Taking complements in $G$, we see that $Z_d=Z_e$ on $\Reg_s$, and $B(s,d)=B(s,e)$. So we may assume that $d\le e$. Let $D_0\ge2$ be the number given by Theorem~\ref{thm:factors}(ii) for $\Delta=2$ and for $\eta$ in place of $\eps$, and let $D_0'$ be the number given by the same theorem for $\Delta=D_0$ and $\eta$. We assume that
\[
 K\ge\max(2D_0,D_0'),
\]
so that $e\ge s/2\ge D_0$. In what follows $o(1)$ refers to $N\to\infty$ and depends only on $\eps$ and $N$. For $N$ large, $N/4\le N-1-b$, so that all degrees smaller than $N/4$ satisfy the upper bound required in Theorem~\ref{thm:factors}(ii). Let $(G_1,G_2)$ be uniform in $\mathcal L_{d,e}$.

\emph{A variable $X$ and a function $Y$.} For $(G_1,G_2)\in\mathcal L_{d,e}$ and $G\in\Reg_s$ define
\begin{align*}
 X&=f_d(G_1)\,f_e(G_2), & Y(G)&=\frac{\Col_a(G)}{M_{d,a}M_{e,a}\,B(s,d)}=\frac{\Col_a(G)}{M_{s,a}} & &\text{if }d\ge D_0,\\
 X&=f_e(G_2), & Y(G)&=\frac{T_\aaa(G)}{M_{e,a}\,B(s,d)},\quad\aaa=(d,\underbrace{a,\dots,a}_{e/a}), & &\text{if }d<D_0 .
\end{align*}
In the first line we used $M_{s,a}=M_{d,a}M_{e,a}B(s,d)$, which follows from \eqref{eq:B} and \eqref{eq:Ma}, because $(d/a-1)+(e/a-1)+1=s/a-1$. In the second line, \eqref{eq:M} gives $M_\aaa=M_{e,a}B(s,d)\,\e^{u(d)/N}$, so that $Y=(1+o(1))\,T_\aaa/M_\aaa$. In both cases
\begin{equation}\label{eq:sumX}
 \sum_{\substack{(G_1,G_2)\in\mathcal L_{d,e}\\G_1\cup G_2=G}}X(G_1,G_2)=B(s,d)\,Y(G)\qquad(G\in\Reg_s).
\end{equation}
Indeed, in the first case $\sum\Col_a(G_1)\Col_a(G_2)=\Col_a(G)$: an ordered partition of $G$ into $a$-factors is a choice of the union $G_1$ of its first $d/a$ factors, of such a partition of $G_1$ and of one of $G_2=G\setminus G_1$. The second case is similar, with $\sum\Col_a(G\setminus G_1)=T_\aaa(G)$. Moreover
\begin{equation}\label{eq:Y}
 \E_sY=1+o(1),\qquad\E_s|Y-1|\le\eta+o(1).
\end{equation}
This is Theorem~\ref{thm:factors}: if $d\ge D_0$, for a list of entries $a\le2$ with sum $s\ge D_0$; if $d<D_0$, for the list $\aaa$, whose entries are at most $D_0$ and whose sum is $s\ge D_0'$.

\emph{The variable $X$ is close to $1$.} By \eqref{eq:sumX}, \eqref{eq:Y} and Lemma~\ref{lem:pairs}(i),
\[
 \E X=\frac{|\Reg_s|\,B(s,d)}{|\mathcal L_{d,e}|}\,\E_sY=1+o(1).
\]
Next we bound $\E(1-X)^+$. The function $(1-f_e)^+$ takes its values in $[0,1]$. By Lemma~\ref{lem:pairs}(ii) and Theorem~\ref{thm:factors}(ii), where $e\ge D_0$,
\[
 \E\bigl(1-f_e(G_2)\bigr)^+\le\E_e(1-f_e)^++o(1)\le\eta+o(1).
\]
If $d\ge D_0$ the same holds for $f_d(G_1)$. By Lemma~\ref{lem:positive}, $\E(1-X)^+\le2\eta+o(1)$ in both cases. Hence
\[
 \E|X-1|=\E X-1+2\,\E(1-X)^+\le4\eta+o(1).
\]

\emph{Conclusion.} For $G\in\Reg_s$ the number of pairs in $\mathcal L_{d,e}$ with union $G$ is $Z_d(G)$. By \eqref{eq:sumX}, $Z_d(G)-B(s,d)\,Y(G)$ is the sum of $1-X$ over these pairs. Summing over $G$,
\[
 \E_s\Bigl|\frac{Z_d}{B(s,d)}-Y\Bigr|\le\frac{|\mathcal L_{d,e}|}{|\Reg_s|\,B(s,d)}\,\E|X-1|\le4\eta+o(1).
\]
With \eqref{eq:Y} we get $\E_s|Z_d/B(s,d)-1|\le5\eta+o(1)$, which is at most $6\eta=\eps$ for $N$ large, hence if $K$ is large.\qed

\subsection{Proof of Theorem \ref{thm:pair}}
Let $0<\eps\le1$ and $\eta=\eps/6$, and let $K_0$ be the number given by Theorem~\ref{thm:number} for $\eta$ in place of $\eps$. Put $K=K_0+1$.

(i) Let $s=d_1+d_2$, $K\le s\le N-1$. For $G\in\Reg_s$ the number of pairs in $\mathcal L_{d_1,d_2}$ with union $G$ is $Z_{d_1}(G)$, and $1\le d_1<s$. By Theorem~\ref{thm:number} and Lemma~\ref{lem:renorm}, with $M=B(s,d_1)$, the set $\mathcal L_{d_1,d_2}$ is not empty, and the law of $G_1\cup G_2$ is at distance at most $2\eta\le\eps$ from $\mu_s$.

(ii) Suppose also that $N-d_1\ge K$ and $N-d_2\ge K$. We show that the law of $G_1$ is at distance at most $2\eta$ from $\mu_{d_1}$. If $d_1+d_2=D$, then $G_2=G_1^{\mathsf c}$, and $G_1$ is exactly uniform. Otherwise $d_2<D-d_1$. For $G_1\in\Reg_{d_1}$ the number of graphs $G_2$ with $(G_1,G_2)\in\mathcal L_{d_1,d_2}$ is $Z_{d_2}(G_1^{\mathsf c})$, and if $G_1\sim\mu_{d_1}$, then $G_1^{\mathsf c}\sim\mu_{D-d_1}$. Since $D-d_1\ge K_0$, Theorem~\ref{thm:number} applies to the degrees $D-d_1$ and $d_2$, and Lemma~\ref{lem:renorm} gives the claim. By symmetry the law of $G_2$ is at distance at most $2\eta$ from $\mu_{d_2}$.

Recall that if $U$ is a random variable with finitely many values and $\mu$ is a law on the same set, one can construct, from $U$ and additional independent randomness, a random variable with law $\mu$ which is equal to $U$ with probability $1-\TV(\mathrm{law}(U),\mu)$ (maximal coupling). Given $(G_1,G_2)$, we do this three times, for $G_1$ and $\mu_{d_1}$, for $G_2$ and $\mu_{d_2}$, and for $G_1\cup G_2$ and $\mu_{d_1+d_2}$, with independent additional randomness. This gives $H_1$, $H_2$ and $H$. The probability that one of the three equalities fails is at most $6\eta=\eps$.\qed

For a sequence of $N$ and degrees with $d_1+d_2\to\infty$, part~(i) says that the distance tends to $0$, which is the existence of a coupling of $G_1\cup G_2$ with a uniform graph such that the two are equal with probability $1-o(1)$. This is the form in which \cite{IMSZ} state the conjecture.

\section{A fixed number of factors}\label{sec:fixed}

\subsection{Proof of Theorem \ref{thm:fixed}}
We argue by induction on $r$. For $r=1$ both sides are equal to $1$. For $r=2$ the statement is \eqref{eq:regular}. Let $r\ge3$, and suppose that the theorem holds for $r-1$.

Neither side changes when the degrees are permuted. So let $d_r$ be the largest degree; then $d_r\ge D/r$. Put $e=d_{r-1}$ and $g=d_{r-1}+d_r$, and let $\mathbf k=(d_1,\dots,d_{r-2})$ be the list of the other degrees, whose sum is $D-g\ge1$. Given a partition of $K_N$ with degrees $d_1,\dots,d_r$, let $H$ be the union of its last two factors. It is $g$-regular, and
\begin{equation}\label{eq:merge}
 R(d_1,\dots,d_r)=\sum_{H\in\Reg_g}Z_e(H)\,T_{\mathbf k}(H^{\mathsf c}),\qquad \sum_{H\in\Reg_g}T_{\mathbf k}(H^{\mathsf c})=R(d_1,\dots,d_{r-2},g).
\end{equation}
By the definition \eqref{eq:Phi},
\begin{equation}\label{eq:mergePhi}
 \Phi(d_1,\dots,d_{r-2},g)\,B(g,e)=\Phi(d_1,\dots,d_r).
\end{equation}

\emph{The atypical graphs $H$.} Choose the factors of $H^{\mathsf c}$ one after the other, and apply Lemma~\ref{lem:crude} to each choice but the last, for which there is only one possibility. This gives
\[
 T_{\mathbf k}(H^{\mathsf c})\le\e^{4(r-3)N\log N}\,c^{\,r-3}\,\frac{W(D-g)}{\prod_{i=1}^{r-2}W(d_i)}
\]
for \emph{every} $H\in\Reg_g$. Also $Z_e(H)\le\e^{4N\log N}B(g,e)$. By Lemma~\ref{lem:atypical}(i) and \eqref{eq:regular}, the number of atypical graphs in $\Reg_g$ is at most $2\,\e^{-N^{3/2}/2}B(D,g)$ for $N$ large. Since
\[
 B(D,g)\,c^{\,r-3}\,\frac{W(D-g)}{\prod_{i\le r-2}W(d_i)}=\Phi(d_1,\dots,d_{r-2},g),
\]
the atypical $H$ contribute to the first sum in \eqref{eq:merge} at most
\[
 2\,\e^{-N^{3/2}/2+4(r-2)N\log N}\,\Phi(d_1,\dots,d_r)=o(1)\,\Phi(d_1,\dots,d_r),
\]
and in the same way they contribute $o(1)\,\Phi(d_1,\dots,d_{r-2},g)$ to the second one.

\emph{The typical graphs $H$.} For $N\ge2$ we have $g\ge D/r\ge N/(2r)$. By Lemma~\ref{lem:atypical}(ii) and Theorem~\ref{thm:host}, with $c_0=1/(2r)$ and $\delta=\frac1{20}$, $Z_e(H)=(1+o(1))\,B(g,e)$ uniformly over the typical $H\in\Reg_g$. So they contribute to the first sum in \eqref{eq:merge}
\[
 (1+o(1))\,B(g,e)\sum_{H\text{ typical}}T_{\mathbf k}(H^{\mathsf c})=(1+o(1))\,B(g,e)\,\bigl(R(d_1,\dots,d_{r-2},g)+o(1)\,\Phi(d_1,\dots,d_{r-2},g)\bigr).
\]
By the induction hypothesis and \eqref{eq:mergePhi}, this is $(1+o(1))\,\Phi(d_1,\dots,d_r)$. Every $o(1)$ depends only on $r$ and $N$.\qed

\subsection{Two consequences}
The case $r=3$ of Theorem~\ref{thm:fixed} contains the mean in Theorem~\ref{thm:number}, for all degrees. It also gives the probability that two independent random regular graphs are disjoint.

\begin{proposition}\label{prop:mean}
Let $N\to\infty$.
\begin{enumerate}
\item[(i)] Uniformly for $1\le d<s\le N-1$ with $Nd$, $Ns$ even, $\E_sZ_d=(1+o(1))\,B(s,d)$.
\item[(ii)] Let $H_1\sim\mu_{d_1}$ and $H_2\sim\mu_{d_2}$ be independent. Uniformly for $d_1,d_2\ge1$ with $Nd_1$, $Nd_2$ even and $d_1+d_2\le N-2$,
\[
 \PP(H_1\text{ and }H_2\text{ are disjoint})=(1+o(1))\,\frac{W(D-d_1)\,W(D-d_2)}{W(D)\,W(D-d_1-d_2)} .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(i) If $s=D$, then $\E_sZ_d=Z_d(K_N)=|\Reg_d|$, and the claim is \eqref{eq:regular}. If $s<D$, adding the complement of the union gives $|\Reg_s|\,\E_sZ_d=R(d,s-d,D-s)$. Divide the value of Theorem~\ref{thm:fixed} by that of \eqref{eq:regular}.

(ii) The probability is $R(d_1,d_2,D-d_1-d_2)/(|\Reg_{d_1}|\,|\Reg_{d_2}|)$. Use again Theorem~\ref{thm:fixed} and \eqref{eq:regular}.
\end{proof}

For instance, for even $N$ and $d_1=d_2=1$ the limit in~(ii) is $\e^{-1/2}$, as it should be.

\begin{remark}\label{rem:odd}
The parity of $N$ plays a role at two places only: in the proof of Theorem~\ref{thm:host}, where perfect matchings are removed for even $N$ and $2$-factors for odd $N$, and in Section~\ref{sec:pairs}, where the two graphs of a pair are factorized. The statements about perfect matchings, Theorems~\ref{thm:union} and~\ref{thm:count} and Corollaries~\ref{cor:models} and~\ref{cor:contiguity}, have a meaning only for even $N$. For odd $N$ their counterpart for $2$-factors is the case $\aaa=(2,\dots,2)$ of Theorem~\ref{thm:factors}; there the degrees larger than $N-1-b$ are missing (see Question~\ref{q:complete}).
\end{remark}

\section{Hamiltonian decompositions: proof of Theorem \ref{thm:hamilton}}\label{sec:hamilton}

In this section $N=2n+1$, so that $D=2n$ and every vertex degree that occurs is even. We write $f_j=\HD_j/P_j$ on $\Reg_{2j}$, and $e_i=\E_{2i}|H/z_i-1|$. Since $K_N$ has an ordered Hamiltonian decomposition (Walecki; see \HDa{Section~11}), some $2i$-regular graph contains a Hamilton cycle, for every $1\le i\le n$. So $z_i>0$.

The mean of $\HD_j$ is not known when $j$ is large. We use instead an exact identity for the mean of a product.

\begin{lemma}\label{lem:identity}
For $0\le j\le n$,
\begin{equation}\label{eq:identity}
 |\Reg_{2j}|\,P_j\,P_{n-j}=P_n\qquad\text{and}\qquad \E_{2j}\bigl[f_j(G)\,f_{n-j}(\cG)\bigr]=\frac{\HD_n(K_N)}{P_n}.
\end{equation}
For a set $J$ of $j$ elements of $\{1,\dots,n\}$ and $G\in\Reg_{2j}$, the number of ordered Hamiltonian decompositions of $K_N$ in which the cycles with numbers in $J$ have union $G$ is $\HD_j(G)\,\HD_{n-j}(\cG)$.
\end{lemma}
\begin{proof}
The last statement is clear: one chooses a decomposition of $G$ for the numbers in $J$, and a decomposition of $\cG$ for the others. Summing over $G$ gives $\sum_{G\in\Reg_{2j}}\HD_j(G)\HD_{n-j}(\cG)=\HD_n(K_N)$.

The map $(G,F)\mapsto(G\setminus F,F)$ is a bijection from the pairs formed by $G\in\Reg_{2i}$ and a Hamilton cycle $F$ of $G$ to the pairs formed by $K\in\Reg_{2i-2}$ and a Hamilton cycle $F$ of $K^{\mathsf c}\in\Reg_{2(n-i+1)}$. Hence $|\Reg_{2i}|\,z_i=|\Reg_{2i-2}|\,z_{n-i+1}$. Multiplying over $1\le i\le j$ and using $|\Reg_0|=1$,
\[
 |\Reg_{2j}|\,P_j=\prod_{i=1}^jz_{n-i+1}=\frac{P_n}{P_{n-j}} .
\]
This is the first identity, and the second follows by division.
\end{proof}

The corresponding identities for perfect matchings are in \DHo{Section~14}; their analogues for bipartite graphs are used by Mira \cite{Mira}.

\begin{lemma}\label{lem:hminorant}
There is $\theta_n\to0$ such that, for every $j$ with $b\le j\le n-b$, there is a function $h_j$ on $\Reg_{2j}$ with $0\le h_j\le\min(1,f_j)$ and $\E_{2j}h_j\ge1-\theta_n$.
\end{lemma}
\begin{proof}
Put $h_b=\min(1,f_b)$ and, for $i>b$ and $G\in\Reg_{2i}$,
\[
 h_i(G)=w_i(G)\,\frac1{H(G)}\sum_Fh_{i-1}(G\setminus F),\qquad w_i=\bigl(1-|H/z_i-1|\bigr)^+,
\]
where $F$ runs over the Hamilton cycles of $G$, and $h_i(G)=0$ if $H(G)=0$. Since $\HD_i(G)=\sum_F\HD_{i-1}(G\setminus F)$, $P_i=P_{i-1}z_i$ and $w_i\le H/z_i$, induction on $i$ gives $0\le h_i\le\min(1,f_i)$, as in Lemma~\ref{lem:step}.

The proof of Lemma~\ref{lem:kernel}, with Hamilton cycles in place of $a$-factors, shows that removing a uniform Hamilton cycle from $G\sim\mu_{2i}$ gives a graph whose law $\kappa$ satisfies $\sum_K|\kappa(K)-\mu_{2i-2}(K)|\le e_i+e_{n-i+1}$. The constants $4$ are not needed here, because $z_i$ is exactly the mean of $H$. Hence
\[
 \E_{2i}h_i\ge\E_{2i-2}h_{i-1}-2e_i-e_{n-i+1} .
\]
Sum this over $b<i\le j$. Since $j\le n-b$, the indices $i$ and $n-i+1$ all lie in $[b,n]$, and
\[
 \E_{2j}h_j\ge1-\E_{2b}|f_b-1|-3\sum_{i=b}^ne_i .
\]
The right side is $1-o(1)$ by Proposition~\ref{in:hamilton}(ii) and~(iii), and it does not depend on $j$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hamilton}]
Let $b\le j\le n-b$ and $G\sim\mu_{2j}$, so that $\cG\sim\mu_{2(n-j)}$ and $b\le n-j\le n-b$. Put
\[
 f=f_j(G),\quad f'=f_{n-j}(\cG),\quad h=h_j(G),\quad h'=h_{n-j}(\cG).
\]
By Lemma~\ref{lem:identity}, Proposition~\ref{in:hamilton}(i) and Lemma~\ref{lem:hminorant} there is $\eta=\eta_n\to0$, not depending on $j$, such that
\[
 \E ff'\le1+\eta,\qquad\E h\ge1-\eta,\qquad\E h'\ge1-\eta .
\]
From $(1-h)(1-h')\ge0$ we get $\E hh'\ge1-2\eta$. Also $0\le hh'\le\min(1,ff')$.

(i) Lemma~\ref{lem:L1}, applied to $ff'$ and $hh'$, gives $\E|ff'-1|\le5\eta$. Let $|J|=j$. Apply Lemma~\ref{lem:renorm} to the set $\mathcal L$ of the ordered Hamiltonian decompositions of $K_N$, where $U$ sends $(C_1,\dots,C_n)$ to $\bigcup_{i\in J}C_i$. By Lemma~\ref{lem:identity}, $T(G)=\HD_j(G)\HD_{n-j}(\cG)=P_jP_{n-j}\,ff'$. With $M=P_jP_{n-j}$, the lemma bounds the distance in question by $10\eta$ as soon as $\eta\le\frac1{10}$.

(ii) We may assume $\eps\le1$. If $f<1-\eps$ then $1-h>\eps$, which has probability at most $\eta/\eps$. If $f>1+\eps$ and $h'\ge\frac12$, then
\[
 ff'-hh'\ge(f-h)\,h'\ge\frac\eps2 .
\]
Since $ff'-hh'\ge0$ has mean at most $3\eta$, this has probability at most $6\eta/\eps$. Finally $h'<\frac12$ has probability at most $2\eta$. In total $\PP(|f-1|>\eps)\le9\eta/\eps$, which is at most $\eps$ for $n$ large.
\end{proof}

The argument for~(ii) is that of \DHo{Section~14}, where it is used for perfect matchings. For perfect matchings the mean of $\Col$ is now known, and the product is no longer needed.

\section{Proofs of the corollaries, and a remark}\label{sec:consequences}

\begin{proof}[Proof of Corollary~\ref{cor:models}]
Let $p_a,p_b,p_c$ be the three laws. By Proposition~\ref{in:OF}(i), $\TV(p_b,p_c)\to0$. We compare $p_a$ and $p_b$. Let $F=(F_1,\dots,F_d)$ be a $d$-tuple of disjoint perfect matchings with union $G$. Then $p_a(F)$ does not depend on $F$, and $p_b(F)=\Col(\cG)/\Col(K_N)$ depends only on $G$. So under each of the two laws, given that the union is $G$, the tuple is uniform among the $\Col(G)$ tuples with union $G$. It follows that $\TV(p_a,p_b)$ equals the distance between the laws of the unions. Under $p_a$ this law is $\nu_d$, which is at distance $o(1)$ from $\mu_d$ by Theorem~\ref{thm:union}. Under $p_b$ it is at distance $o(1)$ from $\mu_d$ by Proposition~\ref{in:OF}(ii). Hence $\TV(p_a,p_b)\to0$. The last claim follows, since taking the union does not increase the distance.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:contiguity}]
We use the following classical theorem: for every fixed $d\ge3$, the laws $\nu_d$ and $\mu_d$ are contiguous as $N\to\infty$ through the even integers. It is a case of \cite[Theorem~2.2]{HLMPW}, which is attributed there to \cite{Wor}; see also \cite{Janson,MRRW}. We rely on the statement in \cite{HLMPW} and have not consulted the three older works.

Let $\alpha,\beta$ be the two laws $\nu_{d(N)},\mu_{d(N)}$, in either order, and suppose that $\alpha(A_N)\to1$ but $\beta(A_N)\not\to1$. There are $\delta>0$ and an infinite set $S$ of even integers such that $\beta(A_N)\le1-\delta$ for $N\in S$. Either $d(N)$ is unbounded on $S$, or it takes some value infinitely often on $S$. So, replacing $S$ by an infinite subset, we may assume that $d(N)\to\infty$ along $S$, or that $d(N)$ is a constant $d\ge3$ on $S$.

In the first case $\TV(\alpha,\beta)\to0$ along $S$ by Theorem~\ref{thm:union}, so $\beta(A_N)\to1$ along $S$, a contradiction. In the second case let $E_N$ be the set of the $d$-regular graphs on $[N]$ that are not in $A_N$ if $N\in S$, and $E_N=\emptyset$ for the other even $N$. The probability of $E_N$ under $\alpha$ tends to $0$; by contiguity its probability under $\beta$ tends to $0$ as well. Again $\beta(A_N)\to1$ along $S$, a contradiction.
\end{proof}

\begin{remark}\label{rem:two}
When one of the two degrees is bounded, Theorem~\ref{thm:pair}(i) has a shorter proof, which uses only results of \cite{BD}. Fix $\Delta\ge1$, let $1\le a\le\Delta$ and $d\ge1$, and put $j=a+d\le N-1$, with $Na$, $Nd$ even. For $G\in\Reg_j$ the number of pairs of disjoint graphs of degrees $a$ and $d$ with union $G$ is $Z_a(G)$. Let $j\to\infty$; then $N\to\infty$ too. If $j\ge b$, Proposition~\ref{in:local} gives $\E_j|X_{j,a}-1|\le Cj^{-1-\omega}$, where $X_{j,a}$ is a constant multiple of $Z_a$. If $j<b$, Proposition~\ref{in:second} applies to the list $(a,d)$ and shows, as in the proof of Proposition~\ref{prop:L1}, that $Z_a$, divided by a constant, tends to $1$ in $L^1$. In both cases Lemma~\ref{lem:renorm} gives the claim, uniformly in $N$ and $a$.
\end{remark}

\section{Questions}\label{sec:questions}

\begin{enumerate}
\item \emph{Many factors of large degrees.} The conjecture of Hasheminezhad and McKay allows any number $r=o(N)$ of factors. In the proof of Theorem~\ref{thm:fixed} the largest factor must have degree at least a constant multiple of $N$, and the errors of the $r$ steps are not summed. For the lists with an unbounded number of factors that are not covered by \cite{BD,FL}, we have no result. Is the union of several disjoint random regular graphs, with no bound on their number or degrees, close to uniform when the sum of the degrees tends to infinity?

\item\label{q:complete} \emph{Almost complete unions.} Does Theorem~\ref{thm:factors}(ii) hold for all lists with $s\to\infty$, that is, also for $N-1-b<s\le N-1$? In particular, for odd $N$, is the number of ordered partitions of a uniform $2k$-regular graph into $2$-factors concentrated in $L^1$ for \emph{all} $k\to\infty$, as it is for perfect matchings by Theorem~\ref{thm:count}? For perfect matchings this was obtained from the number of one-factorizations of an almost complete graph. For other lists one would need the number of partitions of such a graph into factors of given bounded degrees; we know only its mean over the graphs.

\item\label{q:speed} \emph{Speed of convergence.} None of our theorems gives a speed. For fixed $d\ge3$, \BD{Proposition~5.6} gives the limit of the normalised second moment of $\Col$. With the Cauchy--Schwarz inequality it yields
\[
 \limsup_{N\to\infty}\TV(\nu_d,\mu_d)\le\frac12\bigl(\e^{x_d}-1\bigr)^{1/2},\qquad x_d=\frac{(d-1)^2}2\sum_{i\ge3}\frac1{i\,(d-1)^{i}}=\frac1{6d}+O(d^{-2}).
\]
For fixed $d$ the limit itself should be given by the small subgraph conditioning method, and be of exact order $d^{-1/2}$ for large $d$. What is the true order of the distance when $d$ grows with $N$? For larger $d$ our proof gives a bound which depends on $b$, and we do not expect it to be sharp.

\item \emph{Fluctuations.} Theorem~\ref{thm:count} is a first-order statement. Gao \cite{Gao} proved a central limit theorem for the number of perfect matchings of a random $d$-regular graph, for slowly growing $d$, and conjectured it for a much larger range. Is there a limit law for $\Col$, suitably normalised?

\item \emph{Hamilton cycles.} Is the union of $j$ disjoint Hamilton cycles, uniform among all $j$-tuples of disjoint Hamilton cycles of $K_{2n+1}$, close to $\mu_{2j}$ for all $j\to\infty$? By Lemma~\ref{lem:L1} and Lemma~\ref{lem:hminorant}, for $b\le j\le n-b$ it would suffice to prove that $\E_{2j}\HD_j=(1+o(1))P_j$, that is, to count these $j$-tuples.

\item \emph{Successive choice.} For perfect matchings, Corollary~\ref{cor:models} compares the joint and the successive choice when $N-1-d\to\infty$. We have not studied the successive choice of factors of other bounded degrees.
\end{enumerate}

\section{Formal verification}\label{sec:formal}

Theorems~\ref{thm:union} to~\ref{thm:hamilton}, that is, all the numbered theorems of this article, have been proved in Lean~4 with the library Mathlib (version \leanversion{} of both). The proofs have no unproved hypothesis: the results of Sections~\ref{sec:imported}, \ref{ss:oddimports} and~\ref{ss:oddlocal} that they need are taken from the formal developments of the earlier articles, where they are proved, or are proved again. They use only the standard axioms \leanname{propext}, \leanname{Classical.choice} and \leanname{Quot.sound}. \leanavailability{} \leanaudit{}

Theorems~\ref{thm:pair}, \ref{thm:number}, \ref{thm:fixed} and~\ref{thm:host} are proved separately for even and for odd $N$; the theorems of the text are the conjunctions of the two statements.

{\raggedright\setlength{\parindent}{12pt}%
All the statements are in the file \leanstatements{}, which imports only Mathlib; the name of each proof is given in parentheses. The statements for even $N$, and those of Theorems~\ref{thm:factors} and~\ref{thm:hamilton}, are the following, in the namespace \leanname{RandomUnions}.
\begin{itemize}
\raggedright
\item Theorem~\ref{thm:union}: \leanname{UnionOfMatchings} (\leanname{main_unionOfMatchings}).
\item Theorem~\ref{thm:pair}, even $N$: (i) is \leanname{UnionOfPair} (\leanname{Tail.unionOfPair}) and (ii) is \leanname{SimultaneousCoupling} (\leanname{Tail.simultaneousCoupling}). In~(ii) the random graphs are given by their joint law, a nonnegative function on the quintuples of graphs.
\item Theorem~\ref{thm:count}: (i) is \leanname{MatchingMean} (\leanname{main_matchingMean}) and (ii) is \leanname{MatchingCounts} (\leanname{main_matchingCounts}).
\item Theorem~\ref{thm:number}, even $N$: \leanname{FactorsOfRandom} (\leanname{Tail.factorsOfRandom}).
\item Theorem~\ref{thm:fixed}, even $N$: \leanname{FixedNumberOfFactors} (\leanname{Tail.fixedNumberOfFactors}).
\item Theorem~\ref{thm:factors}, all $N$: (i) is \leanname{FactorMean} (\leanname{main_factorMean}) and (ii) is \leanname{FactorsFrom} (\leanname{main_factorsFrom}). For $s\ge b$ the same facts, with the concentration around the mean, are also stated as \leanname{UnionOfFactors} and \leanname{FactorCounts}.
\item Theorem~\ref{thm:host}, even $N$: \leanname{HostFactors} (\leanname{Host.hostFactors}).
\item Theorem~\ref{thm:hamilton}: (i) is \leanname{UnionOfColours} (\leanname{main_unionOfColours}) and (ii) is \leanname{TypicalHamilton} (\leanname{main_typicalHamilton}).
\end{itemize}
The statements for odd $N$ and even degrees, and their proofs, are in the namespace \leannamespaceodd{}. They use the same definitions.
\begin{itemize}
\raggedright
\item Theorem~\ref{thm:host}: \leanname{HostFactorsOdd} (\leanname{hostFactorsOdd}).
\item Theorem~\ref{thm:number}: \leanname{FactorsOfRandomOdd} (\leanname{factorsOfRandomOdd}).
\item Theorem~\ref{thm:pair}: (i) is \leanname{UnionOfPairOdd} (\leanname{unionOfPairOdd}) and (ii) is \leanname{SimultaneousCouplingOdd} (\leanname{simultaneousCouplingOdd}).
\item Theorem~\ref{thm:fixed}: \leanname{FixedNumberOfFactorsOdd} (\leanname{fixedNumberOfFactorsOdd}).
\end{itemize}
The file also contains four statements on nested random regular graphs, which belong to another article.
\par}

The formal proof follows the text, with the following differences. The first five concern even $N$ or all $N$, the others odd $N$.
\begin{itemize}
\item For matchings and $d\le b$ it uses the second moment of \OF{Proposition~4.1} in place of Proposition~\ref{in:second}.
\item Proposition~\ref{in:second} had been verified before only for $s\ge b$. For Theorem~\ref{thm:factors} the formal proof was repeated with $s$ larger than a constant depending on $\eps$; the explicit bound $\frac1{3(s-1)}$ is not stated in this form.
\item In Proposition~\ref{prop:large} the formal proof shows that $\Col$ is asymptotically the same for all graphs of the given degree, with a constant that contains the term in $q^2$; the value $M_d$ then comes from the mean. The same is done for $d\le b$.
\item Lemma~\ref{lem:Q} is verified, but not by means of Proposition~\ref{in:host}(iii). The formal proof compares two normalisations of $\Col$ on the $l$-regular graphs: by $Q_l$, in the concentration theorems of the earlier developments, and by $M_l$, in Theorem~\ref{thm:count}.
\item In Lemma~\ref{lem:atypical}(i) the formal proof estimates an exponential moment directly instead of quoting Hoeffding's inequality, and it has $\frac18$ in place of $1$ in the exponent of the first bound. Other constants differ as well.
\item For odd $N$, Proposition~\ref{in:oddhost}(ii) and the lower bound used for~(iii) are not obtained from \DHo{Lemma~7.2}. The formal proof orients the graph by means of Hall's theorem and then adds perfect matchings of a bipartite graph one at a time, with the lower bound for permanents of doubly stochastic matrices and Br\'egman's inequality. It gives the weaker bound $\exp(-CN^{8/5})$, which suffices.
\item The other parts of Proposition~\ref{in:oddhost}, and Proposition~\ref{prop:oddlocal}, are proved again in Lean, without any condition on the parity of $N$ and with the exponents as parameters, along the formal proofs that accompany \cite{DH} and \cite{BD}. In these formal proofs the parity of $N$ and the lower bound on $j$ have no other role than the one described in Section~\ref{sec:oddhosts}.
\item In Lemma~\ref{lem:oddshape} the formal proof does not use polynomials with bounded coefficients, but a class of functions which are bounded and Lipschitz in the parameters. The estimates \eqref{eq:oddcentre} are proved without the auxiliary graph $H_0$.
\end{itemize}

The following is \emph{not} verified: Corollaries~\ref{cor:models} and~\ref{cor:contiguity}, which also rest on results from the literature or on statements of \cite{OF} that are only partly formalised; Proposition~\ref{prop:mean}; Remark~\ref{rem:two}; the values in Table~\ref{tab:ten}; and the bound in Question~\ref{q:speed}. A formal proof of the theorems does not certify the text, which has to be read on its own.

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. The idea, the proofs, the text and the formalization in Lean are due to Claude Opus~5.6 (Anthropic), used through Claude Code. This holds for even and for odd $N$. The proof for odd $N$ has been read by another AI agent before it was rewritten in the present form. The four earlier articles on which the proofs rest were also produced with the help of AI systems, and each contains its own declaration. The author directed the work. No human expert has reviewed the paper.

\hbadness=3500
\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}